\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.11in,textheight=8.76in,headheight=15pt,headsep=17pt,footskip=32pt]{geometry}
\usepackage{amsmath}
\usepackage{amssymb,amsthm,xcolor,fancyhdr}
\DeclareFontShape{OMX}{cmex}{m}{n}{<-> cmex10}{}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{RGB}{26,51,72}
\definecolor{sea}{RGB}{0,91,94}
\hypersetup{pdftitle={Borel version of Martin conjecture},pdfauthor={},linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Cant}{2^\omega}
\newcommand{\C}{\mathcal C}
\newcommand{\Hil}{\mathcal H}
\newcommand{\ML}{\mathrm{MLR}}
\newcommand{\T}{\mathrm T}
\newcommand{\leT}{\leq_{\T}}
\newcommand{\eqT}{\equiv_{\T}}
\newcommand{\ltT}{<_{\T}}
\newcommand{\leM}{\leq_{\mathrm M}}
\newcommand{\eqM}{\equiv_{\mathrm M}}
\newcommand{\ltM}{<_{\mathrm M}}
\newcommand{\pref}{\mathbin{\upharpoonright}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathcal R}
\newcommand{\cls}{\Pi^0_1}
\newcommand{\subhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\Id}{\mathrm{id}}
\newcommand{\cl}{\operatorname{cl}}

\title{Borel version of Martin conjecture}
\author{Ruijun Wang}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{empty}
  \noindent{\color{sea}\small COMPUTABILITY THEORY\enspace $\cdot$\enspace DESCRIPTIVE SET THEORY}
  \par\vspace{4pt}\noindent{\color{ink}\rule{\linewidth}{0.6pt}}\par
  \vspace{14pt}\noindent{\LARGE\bfseries\color{ink}\@title\par}\vspace{13pt}}
\makeatother

\begin{document}
\maketitle
\noindent\textbf{Abstract.}
We prove that both parts of the Borel version of Martin's conjecture are true in ZFC.
{\small\tableofcontents\par}
\section{Introduction}\label{sec:intro}
Write $\C=\Cant$ for Cantor space and $x\leT y$ if a Turing machine
with oracle $y$ computes $x$. Write $x\eqT y$ for mutual reducibility,
$\deg_{\T}(x)$ for the equivalence class of $x$, and $\mathcal D_{\T}$
for the partially ordered set of these classes. The join $x\oplus y$
interleaves their bits. A function $F\colon\C\to\C$ is \emph{Turing
invariant} if $x\eqT y$ implies $F(x)\eqT F(y)$.

A \emph{cone} is a set $\{x:b\leT x\}$, with base $b$. A property holds
\emph{eventually}, or for \emph{all sufficiently high} $x$, if it holds
on a cone. We compare functions by
\[
 F\leM G
 \quad\Longleftrightarrow\quad
 \exists b\in\C\ \forall x\in\C\quad
 b\leT x\ \Longrightarrow\ F(x)\leT G(x).
\]
Write $\eqM$ for mutual comparison, $\ltM$ for its strict part and
$\Id(x)=x$. Countably many cones contain a common cone, since one
real can encode all their bases. In particular $F\eqM G$ means
$F(x)\eqT G(x)$ on a single cone.

\begin{theorem}[Part I]\label{th:first}
Let $F\colon\C\to\C$ be Borel and Turing invariant. Exactly one of the
following holds.
\begin{enumerate}
\item There are $b,c\in\C$ such that $F(x)\eqT c$ for every $x\geq_{\T}b$.
\item $\Id\leM F$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Part II]\label{th:main}
Let $F\colon\C\to\C$ be Borel and Turing invariant, and suppose
$\Id\leM F$. There is a unique $\xi<\omega_1$ such that $F\eqM J_\xi$,
where $J_\xi$ denotes the $\xi$th iterate of the Turing jump starting
at the identity.
\end{theorem}

\begin{corollary}\label{cor:rank}
Modulo $\eqM$, the functions of Part~II form a well-order of type
$\omega_1$ under $\leM$. The operation $F\mapsto(x\mapsto F(x)')$
is immediate successor.
\end{corollary}

\subhead{What is fixed at a limit}
At zero take the input, at a successor take the halting problem in the
previous real, and at a nonzero limit join the earlier reals along a
chosen cofinal sequence. Section~\ref{sec:program} constructs invariant
Borel representatives $J_\xi$. Appendix~\ref{sec:literal} proves that
for \emph{every fixed} presentation of the iteration the corresponding
values agree with these representatives in degree on a cone. Thus
$\xi$ is chosen before the presentation, and the base may depend on
the presentation. Even at $\omega$ one cannot in general require a
common base for all choices.

\subhead{Earlier results and two notions of largeness}
The conjecture asks for a classification of definable operations on the
Turing degrees. We treat its Borel version in ZFC. For the formulation,
the uniform theory and earlier results on order-preserving functions
see \cite{MSS,SS,Steel}. A reduction witnessing invariance in this
paper may depend on the particular inputs. The Borel code may contain
arbitrary real parameters.

Lutz and Siskind \cite{LS} established Part~I for Martin-measure-preserving
functions and in particular for order-preserving functions. In the
Borel setting, preservation of Martin measure means that for every
$a$ some cone of inputs has outputs above $a$. Lebesgue measure asks
a different question. Equip $\C$ with the law $\mu$ of independent
fair bits. Following Steifer's work \cite{Steifer}, Bj{\o}rn
Kjos-Hanssen \cite{KH} established the random-slice dichotomy. At each
fixed $b$, either the degree of $F(b\oplus r)$ is constant for
$\mu$-almost all $r$, or $F(b\oplus r)$ computes $b\oplus r$ for
$\mu$-almost all $r$. At a computable base this is the Lebesgue-measure
version of Part~I. In \emph{Lebesgue measure version of Martin conjecture},
Lu Liu \cite[Theorems~1.2 and~1.5, Lemma~1.6 and \S2]{Liu}
gives a proof of the measure theorem, relates it to the slice statement
and develops its applications to classes of degree functions.
We prove the slice statement in Section~\ref{sec:slice}.

The distinction matters. For any noncomputable $a$, the cone above $a$
is null. Indeed, if it had positive measure, one oracle program would
compute $a$ on a positive-measure set. On some cylinder its success
probability would exceed $1/2$. For each bit one could search for a
strict majority among finite computations on that cylinder and so
compute $a$ without an oracle. In particular a conull set can miss a
whole cone.

Srinivasan \cite{Srinivasan} proved the Borel case of Part~I.
We follow the proof in \cite[\S\S3--8]{Srinivasan}, using random least elements of
closed sets, selection games, fixed points
and changes of measure. The square argument in Section~\ref{sec:square}
also uses ideas of Steifer \cite{Steifer}. The treatment of names for
points in a countable cube is related to Miller's continuous degrees
\cite{Miller}. A separate treatment of the Borel case of Part~II is
given in Slutsky's preprint \cite{Slutsky}. We use common preliminaries for the two
parts and derive the order
of all the functions in Corollary~\ref{cor:all}.

\subhead{How the two proofs fit together}
Sections~\ref{sec:slice}--\ref{sec:exclude} prove Part~I. We first reduce failure of
$\Id\leM F$ to stability under adjoining
a random real. Stability makes the output degree readable by one of
countably many Borel functions of a least random point. If no degree
were constant on a cone, changes of variables along the rows would
rule out every such reading.

Sections~\ref{sec:recovery}--\ref{sec:end} prove Part~II starting from $\Id\leM F$.
Every Borel map has a countable
jump upper bound on a cone. For each countable nonzero limit $\lambda$
and each countable $\alpha$ the two implications needed for induction are
\begin{align}
 (\forall\gamma<\lambda\quad J_\gamma\leM F)
      &\ \Longrightarrow\ J_\lambda\leM F,\label{eq:limit}\\
 J_\alpha\ltM F &\ \Longrightarrow\ J_{\alpha+1}\leM F.\label{eq:succ}
\end{align}
Even a real computing every finite jump separately need not come with
a computable sequence of indices for their reductions. The limit step
recovers a whole join by compact projection. The same argument shows
that when a successor is missing, one row remains random relative to
the output. That row bounds the times of partial computations. We use
these bounds to test finite output words at a sequence of cuts. A
failure of \eqref{eq:succ} would force a word of probability one to
have probability at most $1/2$.

\subhead{Background}
We assume basic integration and product probability.
Appendix~\ref{sec:tools} gives the measure and fixed-point arguments
used below. Appendix~\ref{sec:det} proves the Borel determinacy
theorem used for selection.

\subhead{AI declaration}
AI model is gpt 6.3, primarily AIGC. The proof is formalized in Lean and available on \href{https://github.com/RayjunWang/Martinconjecture}{github}. The author has reviewed formal statements.
\section{Ordered arrays and compact minimization}\label{sec:marks}

\subsection{Codes and effective conventions}

Fix a computable pairing $\langle\cdot,\cdot\rangle$ of natural numbers,
nondecreasing in each argument, with computable projections. Use it
also for finite tuples and for joining columns. We take $\N$ to start
at zero. An oracle program produces a partial sequence by running on
the successive bit addresses. A prescribed answer at a prescribed
address is an open condition on the oracle, since each halting run
consults only a finite string. Thus totality with binary answers,
agreement with a given real and Turing reducibility are Borel, by
countable intersections and a countable union over programs.
A Turing degree is countable. A section of a Borel subset of a product
has measure depending Borelly on the parameter, by the monotone class
argument starting with rectangles.

For $x\in\C$ write $x'(\langle e,n\rangle)=1$ if program $e$ with
oracle $x$ halts on $n$. There is a fixed column of $x'$ coding $x$.
The jump strictly raises degree, since a decider in $x$ for its own
halting problem would allow a program on input $e$ to halt exactly
when program $e$ on input $e$ does not halt. Simulation translates
reductions to reductions between jumps. We use an enumeration in
which finite parameters and calls to other programs can be compiled
effectively into an index.

We will occasionally specify a procedure with access to its own
index. To recall the justification, let $s(a,b)$ be the index of
program $a$ with its first integer argument fixed to $b$.
For a proposed algorithm $\Psi(e,u)$ take an index $a$ for
$(b,u)\mapsto\Psi(s(b,b),u)$. Then $e=s(a,a)$ computes
$\Psi(e,u)$, with any oracle passed unchanged. This observation
justifies recursive calls even when the proof of termination uses a
noncomputable well-order.

Throughout, codes for fixed continuous maps may be taken to list
clopen tables for the output bits. For maps into a countable product
of intervals one can instead give rational approximations on finite
clopen partitions with uniform error tending effectively to zero.
We use compactness to pass from open covers to finite certificates.
A partial continuous binary operation on a subspace can be given
by two ambient open answers per bit which are disjoint on that
subspace. A code for these opens suffices to run the operation on
its domain by a search. The same coding conventions apply to fixed
closed sets, using their open complements. No uniform code for
arbitrary Borel functions is assumed.

In a given argument we use fixed countable orders and countably many other fixed
objects. They may be coded in the base of the cone before choosing the final input.
When a procedure uses such data at an individual high input $x$, the index of a
reduction of the code to $x$ is allowed as finite advice. We never presume this index
is uniform over the cone. Data selected \emph{after} $x$ has been fixed will be
accounted for separately.

Write $\mu$ for fair product measure on binary coordinates, including any finite or
countable product of copies of $\C$. The notation $u\pref n$ denotes the first $n$
bits and $[\sigma]$ is the cylinder of extensions of $\sigma$. A clopen table is a
finite partition by finite bit conditions, together with the values on its cells. We
can always use a common finite list of coordinates. All rational comparisons involving
such a table and fair integration on a subset of coordinates are decidable.

\subhead{Relative randomness}
An open set is effective in $x$ if a list of cylinders generating it can
be enumerated with oracle $x$. A $\cls(x)$ class is the complement of
such a set. A Martin-L\"of test in $x$ consists of uniformly $x$-effectively
open sets $U_n$ of measure at most $2^{-n}$. A point is \emph{random
over $x$}, written $u\in\ML^x$, if it avoids the intersection of
every such test. We use the same definition on arrays via a fixed
enumeration of their bits. A computable reindexing of bits preserves
randomness, and projection onto a computably specified subarray
preserves randomness for its product law. Both facts follow by pulling
tests back. The same arguments relativize to any oracle computing the
relevant codes. We recall the details needed here, with general
background in \cite{DH}.

There is a universal test $U_n^x$ effectively open jointly in the
oracle and the tested point. For the $e$th proposed test keep a
cylinder at level $k$ only if adjoining it to the finite union so far
leaves measure at most $2^{-k}$. This finite decision leaves a genuine
test unchanged. Union the clipped levels $n+e+1$ over all $e$.
Every nonrandom point belongs to every resulting level. In particular
randomness is a Borel predicate. Events uniformly effectively open with
an effectively summable sequence of upper bounds are met only finitely
often by a random point, by taking suitably late tail unions.

\begin{lemma}[Product randomness]\label{lem:product}
For independent fair coordinates, $(r,z)$ is random over $x$ if and
only if $r$ is random over $x$ and $z$ is random over $x\oplus r$.
The roles may be interchanged.
\end{lemma}
\begin{proof}
A test on the first coordinate pulls back to the pair. The universal
test for $z$ with oracle $x\oplus r$ gives a test on the pair by Fubini,
since the section bound holds for every $r$. Conversely let $G_n$ be
a pair test. The event in $r$ that the $z$-section of $G_{2n}$ has
measure greater than $2^{-n}$ is effectively open in $x$. One can
certify the inequality by a finite union of rectangles. Its measure is
at most $2^{-n}$. A random $r$ avoids these events from some $n_0$
onward. The corresponding sections, starting at $n_0$, give a test
relative to $x\oplus r$ covering every $z$ for which the pair fails
the original test. Symmetry follows by exchanging the coordinates.
\end{proof}
This is the form of van Lambalgen's theorem used below. In particular
if $z$ is random over $x$ it remains random over $x\oplus r$ for
almost every $r$. A real computable from its oracle is never random over
that oracle, by testing its own prefixes. We also use the following
elementary consequences of compactness.
\begin{itemize}
\item A fixed Borel null set is avoided by every random over every sufficiently high
input. Code open covers of measure at most $2^{-n}$ in the base.
\item Projection of an effectively closed set along a computably compact factor is
effectively closed. One enumerates certificates that the complement covers the compact
fiber. For a closed set given by negative information, containment in a given finite
union of basic open sets is semidecidable on such a compact domain.
\item A nonempty effectively closed set containing a random over the same oracle has
positive measure. Otherwise the finite clopen approximations have measures effectively
searchable below every positive bound. The element of an effectively closed singleton
in Cantor space is computable, by searching to rule out each incorrect bit.
\end{itemize}
A useful basis argument from \cite{RS} is as follows. If $m\in\ML^x$ and $E$ is a
nonempty $\cls(x)$ class of oracles, then $m\in\ML^{x\oplus N}$ for some $N\in E$. The
points in level $k$ of a universal test relative to $x\oplus N$ for \emph{all} $N\in
E$ form an effectively open set in $x$ by projection, of measure at most $2^{-k}$. The
assertion follows by missing one level.

\subsection{One program for a countable hierarchy}\label{sec:program}

Fix a well order $I$ of $\N$, writing $j\prec i$ for its order. Use an effective
pairing function and let $Y_i(k)=Y(\langle i,k\rangle)$. If $S$ is a set of positions,
$Y_S$ leaves the columns of $S$ in place and puts zeros elsewhere. In particular
$Y_{<i}$ uses the predecessors of $i$. For the moment let
\[
        Y_i=(x\oplus Y_{<i})',\qquad
        A_\beta=x\oplus Y_{\{i\,:\,\operatorname{otp}(I_{<i})<\beta\}} .
\]
This unique array exists by well-founded recursion. We use the halting problem
presentation of jump, with $\langle e,n\rangle$ testing program $e$ on input $n$. To
fix the numbering throughout, let the $e$th oracle machine on $n$ search over finite
prefixes of its oracle for a convergent computation of the $e$th ordinary partial
recursive function on the coded prefix and $n$, returning the first witnessed output
in a fixed dovetailing. Every usual oracle program is represented by testing for a
successful run using only the given prefix. This is the precise indexing in
Appendix~\ref{sec:literal}. Each bit is an open test on its oracle. By induction the
columns, and therefore the cuts $A_\beta$, are Borel functions of $x$.

\begin{lemma}\label{lem:program}
Let $U_m\subseteq\C^2$ be open for each $m$. Define $f=f(x)$ by
\[
     f(m)=1\quad\Longleftrightarrow\quad(x,f_{<i})\in U_m,
               \qquad m=\langle i,k\rangle .
\]
For sufficiently high $x$ a single computable change of bit addresses, preserving the
column of every bit, reads all of $f$ from $Y$.
\end{lemma}
\begin{proof}
Choose a real coding enumerations of basic open rectangles for all $U_m$, and take $x$
computing this real. Define
\[
 p(d,m)=\langle d,\langle d,m\rangle\rangle,\qquad
 E_d(r)(m)=r_i(p(d,m)),\qquad m=\langle i,k\rangle .
\]
The operation $E_d$ commutes with masking any set of columns. With a reduction of the
code to $x$ fixed, take a program $e$ which, with oracle $x\oplus r$ and input
$\langle d,m\rangle$, halts exactly if $(x,E_d(r))\in U_m$. It searches for a
rectangle containing this point. Now
\[
   E_e(Y)(m)=1 \quad\Longleftrightarrow\quad
           (x,E_e(Y_{<i}))\in U_m.
\]
The input to the tested program supplies its own index as the parameter $d$. Induction
on $i$ gives $E_e(Y)=f$, and the same address change works on every initial segment.
\end{proof}

Two consequences explain our convention for $J_\beta$.

\begin{enumerate}
\item An initial segment of another presentation can be translated into these columns
by placing its rows in their order here, leaving other answers zero. A requested
halting bit uses only the input and the earlier answers, so its condition is open. The
same argument works if the translated input is computed from $x$ by a fixed oracle
program. Require that each of its finitely many queries in a halting computation
return the requested answer. This gives an open condition even on inputs on which the
translation is partial. Take the join of the codes for the countably many programs
into the base. When the translation is total the simulation gives the true array by
induction. The placement and the extraction maps can be coded in the base too.

Consequently presentations of a given cut are equivalent on a cone, and for high
inputs of equal degree their cuts have equal degree. If $c$ is a base for the latter
assertion, use $c\oplus x$ in place of $x$ for every input. This gives a globally
invariant Borel representative $J_\beta$, equivalent to $A_\beta$ on a cone. At zero
the cut has degree $x$ and we take $J_0=\Id$. At a successor the last column is the
jump of the preceding cut and computes all the data. At a limit the full cut computes
the join of cuts along any fixed coded cofinal sequence in this presentation.
Conversely, to read a column, search the sequence for a cut containing it and use the
same address there.

\item For a Borel map, take well-founded Borel expressions for its countably many bit
events with clopen leaves, complements and countable unions. Order the nodes of this
forest in a countable well order with children before parents, for instance by rank
and then by numerical address. Add unused positions if necessary. Store the answer at
each node in its own column. A complement reads a zero in a known earlier position,
and a union searches for a one among earlier children. These rules and the leaf tests
are open in the data of Lemma~\ref{lem:program}. Reading the root addresses, with
their list coded in the base, proves that some countable iterate bounds the whole map
on a cone.
\end{enumerate}

\subsection{Marks}
We use countably many rows indexed by a well order $I$ presented on the natural
numbers. Put $X=\C^I$. When convenient we identify $I$ with its order type $\delta$
and a row $i$ with its ordinal position. For a positive cut we code the initial rows
at their original addresses with zeros elsewhere. Fair measure and randomness on such
a cut always refer to the retained coordinates alone. A fixed bijection from $I$ to
$\N$ supplies the separate numerical addresses of the rows. The order on $X$ first
compares rows in order $I$, then bits of a row in natural order. Every nonempty closed
class has a least member. At each bit choose zero if compatible with the preceding
choices, using compactness at limits. For a closed family of nonempty classes, the
minima depend Borelly on the parameter. At a bit, compatibility of the earlier data is
a closed condition on those data and the parameter by compact projection. Borel
recursion down the fixed countable list of bits in their well order suffices.

\begin{definition}
A \emph{mark of order $I$ at $x$} is the least member $m$ of a nonempty $\cls(x)$
class in $X$, with $m\in\ML^x$. A cut $\beta\le I$ fixes the rows $m_{<\beta}$, with
indices starting at zero. We identify a cut with the order type of its initial
segment.
\end{definition}
Marks exist by minimizing outside a level of a universal test. An initial segment is
again a mark, by compact projection and preservation of randomness. The empty segment
is understood to have one possible value.

\begin{lemma}\label{lem:degree}
For every sufficiently high $x$ and every mark of the fixed order,
\[
                        x\oplus m_{<\beta}\eqT J_\beta(x)
                              \qquad(\beta\le I).
\]
\end{lemma}
\begin{proof}
Use the column hierarchy of Section~\ref{sec:program}, written in degrees as
\[
             A_\beta=x\oplus\bigoplus_{i<\beta} A_i' .
\]
In this formula every column retains its numerical address.

Let $w_i=x\oplus m_{<i}$. With this oracle the section of the defining class on row
$i$ obtained by projecting away later rows is effectively closed. Its least row is
$m_i$, computable uniformly in $w_i'$ by testing nonemptiness at successive prefixes.
We explain below how to combine these reductions into one computation from $A_\beta$.

For the reverse computation, fix a numbering $j(i)$ of the rows by distinct positive
integers. Use the index of the class as advice. For a test parameter $b\ge1$ and
machine $e\ge0$ put $k=b+j(i)+e+2$. Approximate the least length-$k$ prefix of the
section by the least prefix surviving through successive finite clopen supersets, with
a default if none survive. At the true earlier rows the prefixes are nondecreasing and
eventually correct by compactness. If the $e$-th diagonal computation in $w_i$
converges, forbid in row $i$ the one length-$k$ prefix given by this approximation at
its convergence stage. This is an open test on the whole array effective in $x$. Given
the earlier rows it costs at most $2^{-k}$, so the union over $i,e$ costs at most
$2^{-b}$. Choose one $b$ missed by $m$. To decide the halting bit, answer yes upon
convergence, and answer no if the current prefix agrees with $m_i$ before convergence.
Once it agrees it cannot move again. A later convergence would contradict avoidance.
This computes all $w_i'$ using one procedure with the rows through $i$.

Here are the two uniform computations. With $x$ and the columns $Y_{<\beta}$, the
interpreter for $m_i$ ($i<\beta$) uses $Y_i=A_i'$ to decide each emptiness question in
$w_i$. To translate such a question to a halting question in $A_i$, it simulates $w_i$
by reading $x$ and calling this same interpreter on earlier rows using the columns
available in $A_i$. The translation is on program indices, so it needs no actual
answers from earlier rows at the time of translation.

Conversely, with $x$ and the rows of $m$ below $\beta$, the interpreter for $Y_i$
translates its halting questions in $A_i$ to ones in $w_i$, using its own earlier-row
calls to simulate $Y_{<i}$. It answers the translated questions by the procedure for
$w_i'$ above, reducing an arbitrary halting question to a diagonal one by compiling
the input into a program that ignores its own argument. In either direction the
self-index construction of Section~\ref{sec:marks} gives a single interpreter. In a
call at $i$ the rows at or above $i$ in the simulated earlier array are set to zero.
Induction along $I$ proves totality and correctness, since every recursive simulation
required by the translation uses an earlier position. The single $b$, the order code
reduction and the class index are independent of the requested column.

In this argument the finite approximations to the section can be generated by ignoring
at stage $s$ all but the first $s$ enumerated basic exclusions of the original class
(or those seen by time $s$), fixing the earlier bits they query and projecting the
resulting finite conditions. Compactness identifies the intersection of these
projections with the exact section. Consequently the test constructed with variable
earlier rows really is open on the whole array.
\end{proof}

\subsection{Selection and fixing a minimum}
We say a set is cofinal if it meets every cone. A countable union of noncofinal sets
is noncofinal. We repeatedly use the following form of the selection and minimization
arguments of \cite[Lemmas 3.5--3.6]{Srinivasan}.

\begin{lemma}\label{lem:select}
If $E\subseteq\C$ is cofinal and Borel, there is a continuous map $v\mapsto w(v)$ into
$E$ with $v\leT w(v)$ everywhere and $v\eqT w(v)$ for high $v$.
\end{lemma}
\begin{proof}
Player I writes $v$, player II writes $w$, one bit each in each round. Player II wins
if $w\in E$ and $v\leT w$. Any strategy of I loses against a fixed $w\in E$ computing
that strategy, since the play of I is computable from those data. The payoff is Borel.
By Theorem~\ref{th:det} of Appendix~\ref{sec:det}, II has a winning strategy. Its code
belongs in the cone base.
\end{proof}
In particular, an invariant Borel property is true or false on a cone. In applications
with a mark chosen by an existential condition, fix one class index cofinally by
countability. Its minimum is then Borel and the selected classes form a closed family.
Codes of such families, and of their effective approximations, can be included in a
subsequent base.

\begin{lemma}\label{lem:freeze}
Let $P$ be a nonempty $\cls(x)$ class consisting of $x$-random tapes $R$, and let
$K_R$ be nonempty compact classes of arrays with graph effectively closed in $x$ over
$P$. Suppose their minima are random over $x\oplus R$. The minimum $z$ in the
projection onto the array space is a mark at $x$ and is the actual minimum at every
witnessing tape. The witness class is $\cls(x\oplus z)$, consists of $(x\oplus
z)$-random tapes and has positive measure.
\end{lemma}
\begin{proof}
At a witnessing tape any smaller array in the same class would contradict minimality
in the projection. Thus $z$ is random over $x\oplus R$. Apply van Lambalgen in both
orders and effective compactness.
\end{proof}

We will also apply Lemma~\ref{lem:freeze} after a change of variables. Here is the
precise measure argument.
\begin{lemma}\label{lem:transport}
Fix an oracle $D$ and an effectively closed relation between input and output arrays.
Suppose that a Borel choice of output on almost all inputs has law $\pi$ from fair
inputs, and for all clopen output events $V$,
\[
                            \mu(V)^2\le C\pi(V)
\]
with a fixed integer $C$. Every output random over $D$ has a related input random over $D$.
\end{lemma}
\begin{proof}
The inequality extends to Borel sets by approximation in $\mu+\pi$. For an effective
open input set $U$, the outputs whose every related input is in $U$ form an effective
open set by compact projection. Its $\pi$-measure is at most $\mu(U)$, so its fair
measure is at most $\sqrt{C\mu(U)}$. If all inputs related to a random output were
nonrandom, applying this to sufficiently high levels of a universal test would
contradict randomness of the output.
\end{proof}

We identify a row $a$ with its scalar $\val(a)=\sum_{k\ge0}2^{-k-1}a(k)$ in integral
formulas. We allow either binary expansion in closed scalar equations and fix a Borel
choice for integrations. A random array has no rational scalar row. Several of our
relations copy a row or apply an increasing scalar bijection with parameters
determined by earlier rows and fixed external data. For the moment suppose these
bijections are strictly increasing. Section~\ref{sec:one} treats a map with clipping
at the endpoints. At a reference pair of random arrays an input strictly smaller in
row order must have strictly smaller output. At equal earlier rows the reference
expansions are forced. At the first difference scalar comparison is strict against a
nondyadic reference. Thus the random preimage given by Lemma~\ref{lem:transport} of a
random minimum is the minimum in the compact pullback, even against competitors with
ambiguous expansions.

\section{Part I. Random slices and the cone alternative}\label{sec:slice}

In this and the next two sections let $H\colon\C\to\C$ be Borel and
Turing invariant, with no lower bound assumed. We first prove the
dichotomy of Kjos-Hanssen and the corresponding measure theorem
\cite{KH,Liu}. The main point is to obtain an \emph{actual atom} of an
output distribution from the omission of one oracle. We will use the
following computation also in Part~II.

\subsection{A simultaneous computation along words}

Let $\Omega$ carry a Borel probability $\nu$. Suppose a finite family
of measure-preserving transformations $T_j$, including the identity,
commutes across families with a nonempty finite list
$S_1,\ldots,S_d$ of measure-preserving transformations. Repetitions
are allowed. For $E\subseteq\Omega$ put
\[
 B(E)=\bigl\{p:\#\{i:S_i p\in E\}\ge d/8\bigr\}.
\]
Assume for Borel $E$ that
\begin{equation}\label{eq:smallsets}
 \nu(E)\le 1/32\quad\Longrightarrow\quad \nu(B(E))\le\nu(E)/2 .
\end{equation}
One sufficient condition is that the averaging operator
$M f=d^{-1}\sum_i f\circ S_i$ have norm at most $1/32$ on
mean-zero $L^2$. Apply it to $\ind_E-\nu(E)$. On $B(E)$ the average
is at least $1/16$, so Chebyshev gives even $\nu(E)/4$.

\begin{lemma}[Computation along words]\label{lem:words}
Suppose $\varphi\colon\Omega\to\C$ is Borel and its degree is preserved
almost everywhere by all the letters above. Suppose we have refining
finite Borel partitions generating the Borel sets. For any fixed level,
assume that the cell of any word image of $p$ in both alphabets can be
computed from the word and $\varphi(p)$, with fixed finite advice on
the starting point allowed. Then there is a Borel $K$ with
$\nu(K^c)\le 1/60$ and a single procedure to compute
$\varphi(wp)$ from $\varphi(p)$, the word $w$ in the $T$ letters,
and this advice, whenever $p,wp\in K$.
\end{lemma}
\begin{proof}
At almost every $p$ choose the first tuple of indices realizing all
the reductions
\[
 \varphi(p)\longmapsto\varphi(S_iT_jp),\qquad
 \varphi(S_ip)\longmapsto\varphi(p).
\]
This is a Borel choice from a countable list. Approximate the tuple by
a table on one finite partition with error set $U$ of measure at most
$1/128$. To do this retain finitely many fibers covering all but an
arbitrarily small tail, approximate each in measure by unions of cells,
and resolve overlaps in a fixed order. The finite table is part of
the procedure.

Words are applied in written order. For the empty word return the input.
For a first letter $T_j$ followed by $v$, start voter $i$ with the
forward reduction from the table at $p$. Run the procedure for $v$
starting at $S_iT_jp$. Its intended answer is $\varphi(S_iwp)$ by
commutation. Apply the reverse reduction from the table at $wp$, and
accept a bit as soon as a strict majority agree. All table queries
are for known word images of the original $p$. Dovetail simulations
and answer each oracle query by waiting for the required bit of the
preceding computation. A strict majority of fully correct voters
guarantees termination with the right answer, even if every other
voter gives a wrong bit or runs forever.

Set $E_\varnothing=\varnothing$ and, for this decomposition of $w$, let
\[
 E_w= U\cup w^{-1}U\cup
       \{p:\#\{i:S_iT_jp\in E_v\}\ge d/2\}.
\]
Induction proves correctness outside $E_w$ and
$\nu(E_w)\le 1/32$, using $2/128+(1/32)/2=1/32$.
To make the estimate simultaneous, start at $U$ and iterate
$E\mapsto U\cup B(E)$. Its increasing union $V$ has
$\nu(V)\le 1/64$ and $B(V)\subseteq V$, since the neighbor list is finite.

For each $w$ let $E_{w,n}$ be the exceptional set after prefixing $n$
identity letters, restricted to $p,wp\notin V$. At either endpoint
fewer than $d/8$ neighbors belong to $V$. For a failure of the next
idle step at least $d/2$ neighbors must be exceptional at the previous
step. Discarding those with either endpoint in $V$ still leaves at least
$d/8$ in $E_{w,n}$. Hence
\[
 E_{w,n+1}\subseteq B(E_{w,n}),\qquad
 \nu(E_{w,n})\le 2^{-n}/32.
\]
Use $n=8+c(w)$ for an injective computable numbering of words. Remove
$V$ and all the restricted exceptions with these choices of $n$.
The total cost is at most $1/64+2^{-7}/32<1/60$. On the remaining
set the padded procedure has the asserted property.
\end{proof}

\subsection{A family acting on triangular matrices}

We need letters with two features. They must preserve finite partitions
even when their definitions use a noncomputable parameter, and the $S$
letters must give \eqref{eq:smallsets}. Work over the two-element field.
Let $\mathcal G$ be the group of infinite upper triangular matrices
with ones on the diagonal, indexed from zero. Give the strict upper
entries independent fair bits. Multiplication and inversion are
well-defined on each finite leading square and commute with restriction.
Left and right multiplication by any fixed element preserve the law,
since they permute each finite group. On
\[
             \Omega=\mathcal G\times\C\times\C
\]
use the product law. The level $n$ partition records the leading
$(n+1)$-square and the first $n(n+1)/2$ bits of each auxiliary
stream. View the first auxiliary stream $u$ as a matrix $U$ by
enumerating the strict upper entries in order of increasing column.

\begin{lemma}\label{lem:mixtri}
There is a finite list of computable, computably invertible
measure-preserving maps of $\Omega$ inducing permutations of every
level, commuting with all left translations of the matrix coordinate,
and satisfying \eqref{eq:smallsets}.
\end{lemma}
\begin{proof}
First mix the two auxiliary streams $(u,v)$. For a delay $1\le k\le16$
write $D_kv$ for $v$ preceded by $k$ zeros. Use the two kinds of shears
\[
 (u,v)\mapsto(u+D_kv,v),\qquad (u,v)\mapsto(u,v+D_ku).
\]
Here addition of streams is coordinatewise modulo two. Each map is
an involution preserving all finite prefix laws. Let $P$ average
over flips of the first sixteen bits of both streams. Let $A$ average
over the thirty-two shears, acting by composition on functions.
We claim that $\|AP f\|_2^2\le(25/32)\|f\|_2^2$ for centered $f$.

To see this, use the Walsh characters
$(-1)^{\sum_{i\in E}u(i)+\sum_{j\in F}v(j)}$ for finite $E,F$.
They are an orthonormal basis, by the finite-cube expansion and density.
In $Pf$ all remaining frequencies have their first occupied index
at least sixteen. Separate them into $f_1,f_2$ according as that
index occurs first in $u$ or $v$, assigning ties to $u$.
For a character of $f_1$ with first index $n$, the first shear leaves
the first $u$ index $n$ and makes the first $v$ index $n-k$.
The two indices recover $k$. Thus the sixteen images of $f_1$
are mutually orthogonal. The corresponding sixteen images of $f_2$
under the second shear are likewise orthogonal. Bounding the other
averages by one gives
\[
 \|APf\|_2\le\tfrac58(\|f_1\|_2+\|f_2\|_2)
       \le\tfrac{5\sqrt2}{8}\|f\|_2 .
\]
Let $L=(AP)^{64}$. It has centered norm at most
$(25/32)^{32}<1/256$ and is an average over a finite list.

On the product space let $L$ act on the auxiliary variables.
Between two such averages use $R(g,u,v)=(gU,u,v)$, acting by composition.
For centered $f$ decompose $f=f_0+f_1$ into its auxiliary mean and its
orthogonal remainder. The inner $L$ contracts $f_1$ by $1/256$.
It fixes $f_0$, but $f_0(gU)$ has auxiliary mean zero for every $g$,
so the outer $L$ contracts this term. Consequently
\[
 \|L((Lf)\circ R)\|_2
 \le(\|f_0\|_2+\|f_1\|_2)/256<\|f\|_2/32
\]
for nonzero $f$. Every transformation in this average has the asserted
commutation and finite-level properties.
\end{proof}

\subsection{Testing an omitted oracle}

\begin{proposition}[Positive fiber]\label{prop:fiber}
Fix $b\in\C$. Suppose $\varphi\colon\C^2\to\C$ is Borel and
$\varphi(u,v)\eqT\varphi(u',v')$ whenever
$b\oplus(u\oplus v)\eqT b\oplus(u'\oplus v')$. If
$b\not\leT\varphi(u,v)$ everywhere, then some value of $\varphi$
has a fiber of positive product measure.
\end{proposition}
\begin{proof}
Identify the first argument with the zeroth row of $g$ after its
diagonal entry. Use a fixed computable bijection of the remaining
bits of $\Omega$ with the second argument. Each operation of
Lemma~\ref{lem:mixtri} preserves the output degree, since both it
and its inverse are computable. The same is true for left row operations
computable together with their inverses in $b$.

For $j\ge1$ let $A_j$ add row $j$ to row zero. Our finite $T$ alphabet
contains the identity, $A_1$, and the following six operations.
Choose a parity and a symbol $a\in\{*,0,1\}$. For each $i$ of that
parity add row $i+2$ to row $i+1$ if $a=*$ or if $a\ne b(i)$.
These simultaneous operations are involutions, since the pairs of rows
are disjoint. They commute with each $S$ of Lemma~\ref{lem:mixtri} by
associativity of matrix multiplication. All our letters permute every
level. At the level needed by Lemma~\ref{lem:words} we can store the
finite permutations and the starting cell in the program. Thus the
procedure needs no oracle for $b$. Denote its good set by $K_1$.

Suppose a word acts as $A_{i+1}$, and let $D$ be the parity operation
for $i$ with symbol $a$. Performing the word, then $D$, then the word,
then $D$ leaves all lower rows unchanged. Row zero receives the sum of
the old and modified versions of row $i+1$. The result is $A_{i+2}$
if the operation acted on that row, and the identity otherwise.
Starting with the identity in place of the word gives the identity
in either case. We may therefore construct, computably from $i,c$
and any finite list $E$ of integers $j\ge i+2$, a word $w(i,c,E)$ with
the following action.
\[
 \begin{cases}
  \text{the identity},&c=b(i),\\
  \text{add the rows in $E$ to row zero},&c\ne b(i).
 \end{cases}
\]
Indeed use successive $*$ operations to reach $A_{i+1}$, use the
symbol $c$ at step $i$, and use further $*$ operations to reach
each requested row, concatenating the resulting words. The distinction
between constructing a word and evaluating its action is essential
here. The former uses no bits of $b$.

Fix $p\in K_1$. If for every $i$ there were a wrong guess returning
to $K_1$ with changed output, then $\varphi(p)$ would compute $b$.
For the desired $i$, run the procedure of Lemma~\ref{lem:words} for
all guesses and finite lists, looking for any output bit disagreeing
with $\varphi(p)$. A correct guess always returns to $p$, so can never
give a discrepancy. Some wrong guess must yield one. Taking its
opposite computes $b(i)$, a contradiction. Therefore at some $i$ all
returns to $K_1$ obtained by adding any finite collection of rows
$j\ge i+2$ preserve the exact value of $\varphi$. The assertion
for a fixed $i$ is Borel.

Repeat the construction interchanging the two arguments, yielding
$K_2$. Since each omitted measure is at most $1/60$, we can restrict
$K_1\cap K_2$ to a Borel subset $E$ of positive measure with fixed
indices $i_1,i_2$ for the preceding assertion in the two directions
and fixed initial strings of lengths $i_1+1,i_2+1$ respectively.
In a section with the second argument fixed, all rows below the
zeroth are fixed. The translations of the first stream generated by
rows $j\ge i_1+2$ are dense among translations fixing its prescribed
prefix. In fact the leading one in column $j$ lets us set each
remaining bit successively without changing earlier ones.

In every positive-measure such section $\varphi$ is almost everywhere
constant as a real. Otherwise some bit splits the section into positive
pieces $B_0,B_1$. Averaging translations $h$ fixing the prescribed
prefix gives positive mean overlap $\mu((B_0+h)\cap B_1)$, by Fubini
on that prefix cylinder. The overlap varies continuously with $h$,
by approximation in measure by clopen sets. One of the allowed
translations gives positive overlap, contradicting exact agreement
on returns. The same conclusion holds for positive sections in the
other direction.

Finally, the almost sure section value in each direction can be chosen
Borelly, by comparing the two section masses of each bit and taking zero
on empty sections. We thus have Borel $a(u),d(v)$ with
$\varphi(u,v)=a(u)=d(v)$ for almost every $(u,v)\in E$. Fix a $u$
for which the equality holds on a positive section. The set of $v$
with $d(v)=a(u)$ and a positive section of $E$ then has positive
measure, since zero sections contribute no mass by Fubini. On almost
all of each of these positive sections the value is $a(u)$.
Integrating the sections proves the assertion.
\end{proof}

\begin{theorem}[Random-slice dichotomy, Kjos-Hanssen]\label{th:slice}
For every fixed $b$ either $H(b\oplus r)$ has almost surely constant
degree or $b\oplus r\leT H(b\oplus r)$ for almost every $r$.
\end{theorem}
\begin{proof}
For fixed $a$, each event
$\{t:H(a\oplus t)\eqT c\}$, and also
$\{t:a\leT H(a\oplus t)\}$, is unchanged by finite changes to $t$.
Such a Borel event has probability zero or one, since it is independent
of every finite initial string. If the second event is null, modify
$H(a\oplus t)$ on this null set to be one fixed value that does not
compute $a$. Such a value exists by nullity. The modified function
still preserves degree on pairs having $a\oplus t$ equivalent, since
the modified set is a union of these classes. Splitting $t$ into two
fair streams, Proposition~\ref{prop:fiber} gives a positive fiber.
It follows that the original function has almost surely constant
degree.

Now suppose the degree on the $b$-slice is not almost surely constant.
Put $h(z,t)=H(b\oplus(z\oplus t))$. The set of $z$ for which
$h(z,t)$ has almost surely constant degree in $t$ is Borel, by
testing equality in degree on two independent samples of $t$.
It is invariant under finite changes to $z$. If conull, it would imply
that two independent values $h(z,t)$ and $h(z',t')$ are almost surely
equivalent. Indeed, compare first to $h(z,t')$ and then to $h(z',t')$,
using the symmetry in degree between $z$ and $t$. Fubini would give
a constant degree on the original slice. Thus the set is null.
Apply the first paragraph with $a=b\oplus z$ to conclude that
$b\oplus z\leT h(z,t)$ for almost every pair. Symmetry also gives
$b\oplus t\leT h(z,t)$. Joining proves the result. The alternatives are disjoint,
since only countably many $r$ can be computed from any one real.
\end{proof}

\begin{definition}
A map $H$ is \emph{steady on a cone} if for all sufficiently high $x$,
\begin{equation}\label{eq:steady}
              H(x\oplus r)\eqT H(x)
                    \qquad\text{for $\mu$-almost every $r$.}
\end{equation}
The exceptional null set may depend on $x$.
\end{definition}

\begin{lemma}\label{lem:steady}
If $\Id\not\leM H$, then $H$ is steady on a cone.
\end{lemma}
\begin{proof}
The Borel invariant predicate $x\leT H(x)$ fails on a cone by
Lemma~\ref{lem:select}. For any $b$ on this cone the computing
alternative of Theorem~\ref{th:slice} is impossible. Fix $c$ with
$H(b\oplus r)\eqT c$ almost surely. By interleaving and Fubini some
$r$ has both this property and $H(b\oplus(r\oplus t))\eqT c$ for
almost every $t$. Thus $x=b\oplus r$ satisfies \eqref{eq:steady}.
Such $x$ are cofinal, and the property is Borel and degree invariant.
Another application of Lemma~\ref{lem:select} concludes the proof.
\end{proof}

\section{Reading a steady output from a least point}\label{sec:capture}
Fix $H$ steady on a cone. Choose an order of type $\delta$ such that
$H\leM J_\delta$ and write $X=\C^I$ as in Section~\ref{sec:marks}.
By Lemma~\ref{lem:degree}, $H(x)$ can be computed from $x$ and
\emph{any} mark at a sufficiently high $x$. The point of the next
proposition is to remove $x$ from this description.

\begin{proposition}\label{prop:capture}
There is a countable family of Borel functions $f_s\colon X\to\C$
such that for each sufficiently high $x$ there are a mark $z$ at
$x$ and an index $s$ with $f_s(z)\eqT H(x)$.
\end{proposition}

We prove the proposition in three steps. First we introduce redundant
names of a parameter and average computations over these names.
A fixed point then lets us keep track of the computations at limits.
Finally we code the input in a sequence of finite choices and show
that one finite stage already gives the entire output.

\subsection{A common degree and a common minimum}

Write $\Hil=[0,1]^\N$. Given $b,r\in\C$ and $p\in\Hil$, set
\[
 Y(b,p,r)=b\oplus (r\oplus c),\qquad
 c(i,q)=\ind_{\{p_i-\val(r)<q\}}\qquad(i\in\N,\ q\in\Q).
\]
We call $r$ \emph{regular} for $p$ if none of these comparisons is
an equality. For fixed $p$ almost every $r$ is regular. When discussing
compactness, allow either answer at equality. The relation between $p$
and such a name $r\oplus c$ is closed. The name determines $p$
uniquely and continuously, by rational separation and compactness.
One can compute rational approximations of arbitrary accuracy to $p_i$
by looking for close upper and lower bounds for $p_i-\val(r)$.
In particular, with a name and another regular tape $t$ one can compute
the name with tape $t$ by strict comparisons.

\begin{lemma}\label{lem:steadyname}
For all sufficiently high $b$ and \emph{every} $p\in\Hil$ there are a
real $d$ and an array $m$ such that for almost every $r$, with
$y=Y(b,p,r)$, the following hold.
\[
           d\eqT H(y),\qquad
           m\text{ is a mark at }y,\qquad d\leT y\oplus m.
\]
\end{lemma}
\begin{proof}
Write $y_r=Y(b,p,r)$. For regular tapes $r,t$ the preceding recoding
gives $y_r\oplus t\eqT y_t\oplus r$. By steadiness and Fubini,
for almost every pair
\[
   H(y_r)\eqT H(y_r\oplus t)\eqT H(y_t\oplus r)\eqT H(y_t).
\]
Fix one section of full measure to obtain $d$.

For each name $a$ of $p$, with both answers allowed at a tie, take
the complement of level one of the universal array test over $b\oplus a$.
Let $K$ be the union of these classes over all the names. It is compact
by projection, and is effectively closed relative to any $y_r$. Indeed
$y_r$ computes $b$ and approximations to $p$, so incompatibility of a
name with $p$ is effectively open. The universal test is open jointly in
the name and the array. Minimize in $K$ to get $m$ and choose one
witnessing name $a$. We have $m\in\ML^{b\oplus a}$. By
Lemma~\ref{lem:product} it stays random over $b\oplus a\oplus r$ for
almost all $r$. This oracle computes $y_r$ at every regular $r$.
So $m$ is the required common mark. The last reduction follows from
$H\leM J_\delta$ and Lemma~\ref{lem:degree}, since $b\leT y_r$.
\end{proof}

\subsection{Storing finite probabilities}

An index $j$ specifies an oracle program and a nonempty cylinder of
tapes. For $i\in\N$, $e\in\{0,1\}$ and $\ell\in\N$ let
\[
 R^\ell_{j,i,e}(b,p,z)
   =\pr_r\bigl(\text{the program with oracle }Y(b,p,r)\oplus z
          \text{ answers }e\text{ at }i\text{ by stage }\ell\bigr)
\]
using fair probability conditional on that cylinder. These functions
are continuous. At a convergent sequence of parameters the finite run
is eventually unchanged at every tape regular for the limiting $p$,
so bounded convergence applies. They increase with the stage and
the two probabilities for a bit sum to at most one.

Say that $j$ \emph{reports} $d$ at $(b,p,z)$ if
\begin{equation}\label{eq:reports}
       \forall i\ \exists \ell\qquad R^\ell_{j,i,d(i)}(b,p,z)>7/8 .
\end{equation}
Existence of a report is Borel and its value, when it exists, is
unique and Borel, by testing the two strict inequalities at each bit.
For $m,d$ as in Lemma~\ref{lem:steadyname} some $j$ satisfies \eqref{eq:reports} at
$(b,p,m)$. One program computes the whole of $d$ on a positive-measure
set of tapes. Choose a cylinder with conditional measure above $7/8$
for this set, by density, and then let the running time increase
separately for each bit.

Enumerate array bits in numerical order when writing cylinders
$[\tau]\subseteq X$. Index the coordinates of $p$ by quadruples
$(j,i,e,\tau)$ and define a continuous self-map of the cube by
\[
     A_{b,\ell}(p)_{j,i,e,\tau}
       = \frac{1}{\mu[\tau]}\int_{[\tau]} R^\ell_{j,i,e}(b,p,z)\,d\mu(z).
\]
It has a fixed point. Indeed fix all but the first $n$ coordinates
to zero and apply the cube fixed-point theorem of Appendix~\ref{sub:fixed}
to the first $n$ equations. Any cluster point as $n$ tends to infinity
satisfies all equations by continuity. Form the compact set
\begin{equation}\label{eq:steadyfix}
  L=\bigcap_N\overline{\bigcup_{\ell\ge N}
         \{(b,p):A_{b,\ell}(p)=p\}} .
\end{equation}
It projects onto every $b$. Taking the closure in \emph{both}
variables is useful when parameters vary later.

For every high $b$, choose $p$ with $(b,p)\in L$. Use
Lemma~\ref{lem:steadyname}, a reporting $j$, and one regular tape
with the stated conclusions. The resulting $y$ are cofinal, since
$b\leT y$. Fix $j$ and an index for the effectively closed class
defining the mark on a cofinal set. More precisely, take the set of all
$y$ naming $(b,p)\in L$ with a regular tape for which this class is
nonempty, its least point is random over $y$, and the fixed $j$ at
that point reports a real of degree $H(y)$. This set is Borel.
The projection to the names is compact before checking regularity,
decoding is continuous there, and minimization and reporting are Borel.

Lemma~\ref{lem:select} gives a continuous choice $y(v)$ in this set
with $y(v)\eqT v$ for high $v$. Denote the corresponding continuous
parameters by $b(v),p(v)$ and the closed family of nonempty classes
by $K_v$. For all high $v$,
\begin{equation}\label{eq:steadyselect}
 \min K_v\in\ML^v,\qquad
 j\text{ reports a real of degree }H(v)
 \text{ at }(b(v),p(v),\min K_v).
\end{equation}

With $j$ fixed, put
\[
  Q_{i,e}(v,z)=\liminf_{n\to\infty}
                 p(v)_{j,i,e,z\pref n}.
\]
The following three properties explain the use of the fixed points.
\begin{enumerate}
\item $Q_{i,0}+Q_{i,1}\le1$ everywhere. This follows from the
inequality for the two finite-stage averages, preserved in $L$.
\item For every $i,e$ the map $v\mapsto Q_{i,e}(v,\cdot)$ is weakly
continuous in $L^2(X,\mu)$. In fact each coordinate for a cylinder is
the mean of the coordinates for its two children, again by passage
to $L$. These values form a bounded martingale, and the average of
$Q_{i,e}(v,\cdot)$ on $[\tau]$ is $p(v)_{j,i,e,\tau}$ by martingale
convergence. Continuity against all $L^2$ functions follows by
density of cylinder functions and the uniform bound.
\item If $j$ reports $d$ at $(b(v),p(v),z)$, then for every $i$
we have $Q_{i,d(i)}(w,z')\ge7/8$ throughout some neighborhood of
$(v,z)$. Indeed one finite-stage strict inequality persists for
nearby $(b,p)$ and all $z'$ in a cylinder about $z$. All later
stages satisfy it too. For a nearby point of $L$, pass to a sequence
of fixed points with stages tending to infinity. The lower bound
holds for every subcylinder of the chosen cylinder and hence for
the liminf at every point there. This argument has no exception
even at a point where the martingale fails to converge.
\end{enumerate}
For a vertex $u\in\C$ define the Borel function
\begin{equation}\label{eq:vertex}
          f_u(z)(i)=\ind_{\{Q_{i,1}(u,z)>1/2\}} .
\end{equation}
Only countably many vertices, all of finite support, will be used.

\subsection{Two lists at each vertex}

We construct a continuous map $(x,t)\mapsto v(x,t)$, using a fair
tape $t$. Think of a vertex $u$ of depth $D$ as a binary sequence
with one $1$ in each of the first $D$ columns and zeros elsewhere.
In column $k<D$ the location of the $1$ has the form
$\langle j_k,(x\oplus t)(k)\rangle$. The root is zero. Given the
next bit $a=(x\oplus t)(D)$, let $u_j$ be the extension putting a
one at location $\langle j,a\rangle$ in column $D$. Then $u_j\to u$
as $j\to\infty$. A state records the finite history, the current
vertex, a width $w\ge D$ and the tape position. Start at width zero
with one tape bit exposed. At each step we will use at least one
fresh bit, so $a$ is always known given $x$ and the exposed prefix.

The choices below are made in advance for every possible state and
next bit. Give the countably many possibilities positive error budgets
of finite total sum, using an injection of their finite descriptions
into $\N$. Write $\eta_D=2^{-D-5}$. For each possibility choose two
finite nonempty lists $A,B$ of children, of power-of-two sizes, and
integers $w\le h\le w'$ with $w'\ge D+1$. Outside a Borel set of $z$
of measure less than the assigned budget we require the following.
\begin{enumerate}
\item For $i<w$ and both $e$,
\[
 \left|\frac{1}{|A|}\sum_{s\in A} Q_{i,e}(s,z)-Q_{i,e}(u,z)\right|
       \le\eta_D .
\]
\item Among the strings $f_s(z)$ for $s\in\{u\}\cup A$, agreement
through the first $h$ bits implies equality as reals.
\item The estimate in the first condition holds with $B$ in place
of $A$ for all $i<h$ and both $e$.
\item Among the strings for $s\in\{u\}\cup A\cup B$, agreement
through the first $w'$ bits implies equality as reals.
\end{enumerate}
Here and below a width $k$ tests indices strictly below $k$.
For the first condition use weak convergence of the finite vector
of functions at $u_j$ to that at $u$. Averages of suitably chosen
terms converge in norm. Indeed the differences form a bounded
weakly null sequence in a Hilbert space. For a prescribed large
power of two $N$ take $N$ terms successively with all off-diagonal
inner products smaller than $1/N$ in absolute value. The squared
norm of their mean is at most $(M^2+1)/N$ if the norms are bounded
by $M$. Chebyshev's inequality gives the claim with arbitrarily
small exceptional measure. For the second condition the event that
two distinct reals agree to length $h$ decreases to the empty set,
and there are finitely many pairs. Choose $h$, then use the same
two arguments to choose $B$ and $w'$, allocating a quarter of the
budget to each condition. This constructs the schedule by recursion
on depth.

The next fresh tape bit chooses the list, and enough further bits
choose uniformly from that list. Move to the resulting child with
width $w'$ and the new tape position. The limiting sequence
$v(x,t)$ is continuous in $(x,t)$ since each column is settled at
a finite stage. For all sufficiently high $x$ and every $t$,
\[
                  v(x,t)\eqT x\oplus t .
\]
One direction searches for the unique $1$ in each column. For the
other use the fixed schedule, coded into the base. For almost every
$z$, at every sufficiently large depth the four conditions hold at
\emph{all} possible states, by summability. Every mark at every
sufficiently high $x$ therefore has this property. This last
qualification lets us choose the mark after the schedule is fixed.

\subsection{Persistence of a whole answer}

\begin{proof}[Proof of Proposition~\ref{prop:capture}]
Fix a sufficiently high $x$. Use the classes $K_{v(x,t)}$ in
\eqref{eq:steadyselect} over tapes $t$ outside level one of the
universal test over $x$. Their graph is effectively closed in $x$
after including the fixed codes in the base. Their minima are random
over $x\oplus t$. Lemma~\ref{lem:freeze} gives a single mark $z$ at
$x$ attaining the minimum on a positive-measure set of tapes.
By steadiness, $H(v(x,t))\eqT H(x)$ for almost every $t$. As the
degree of $H(x)$ is countable, there is one $d\eqT H(x)$ such that
the Borel set
\[
 E=\{t:j\text{ reports }d\text{ at }
            (b(v(x,t)),p(v(x,t)),z)\}
\]
has positive measure. Fix a depth beyond which all four conditions
hold for this $z$.

For a history of at least this depth let $p_*$ be the conditional
probability of $E$ on the exposed tape cylinder. For $i<w$, the
conditional expectation of $Q_{i,d(i)}$ at the next vertex differs
from its value at the present vertex by at most $\eta_D$. Widths
never decrease, so iteration and Fatou's lemma give
\begin{equation}\label{eq:persist}
 Q_{i,d(i)}(u,z)\ \ge\ (7/8)p_*-\sum_{k\ge D}\eta_k
                   \ \ge\ (7/8)p_*-1/16 .
\end{equation}
Indeed, along every tape in $E$ the vertices converge to $v(x,t)$,
where the neighborhood property following \eqref{eq:steadyselect}
gives a liminf of at least $7/8$. Thus $p_*>7/8$ guarantees
$f_u(z)\pref w=d\pref w$, by \eqref{eq:vertex} and the bound on the
sum of the two answers.

Suppose now that $p_*>15/16$. The two conditional probabilities after
choosing the list are both greater than $7/8$. Condition on choosing
$B$ at the first step. Its averaging estimate reaches $h$ and all
later widths are at least $h$. The argument of \eqref{eq:persist},
using the conditional probability on this half, proves agreement at
the parent through $h$. Some child from $A$ has conditional probability
greater than $7/8$, so its answer agrees with $d$ through $w'$.
By the second condition this child's whole answer equals the parent's.
Consequently the parent agrees with $d$ through $w'$.

Among all children some child has conditional probability greater than
$15/16$, since their weighted mean is $p_*$. Its answer agrees with
$d$ through $w'$ and hence equals the parent's whole answer by the
fourth condition. We can now repeat at this child.

By the density theorem there is a history at sufficiently large depth
with $p_*>15/16$. Indeed the exposed prefixes along a density point
have lengths tending to infinity. Starting there and iterating the
last paragraph preserves the entire answer while widths tend to
infinity. It follows that the starting answer is exactly $d$.
The functions in \eqref{eq:vertex} at the countably many finite
vertices suffice.
\end{proof}

\section{Excluding nonconstant readings}\label{sec:exclude}

We retain the hypotheses and the array space of
Section~\ref{sec:capture}. For a cut $i$ and a Borel function $g$ on
arrays, its \emph{law after $i$} at a fixed prefix of rows $<i$
is the law obtained by filling \emph{all} rows starting at $i$
independently and fairly. This convention specifies a law even at
exceptional prefixes.

\begin{proposition}\label{prop:exclude}
Suppose $H$ is steady on a cone and is not constant in degree on
any cone. For each Borel $f\colon X\to\C$, on a cone of $x$ no mark
$m$ at $x$ satisfies $f(m)\eqT H(x)$.
\end{proposition}

The essential step is a change of variables that respects the order
used in taking a minimum. It has to work even when the function
depends on infinitely many rows before a limit.

\begin{lemma}[Variation of a diffuse function]\label{lem:variation}
Let $0<\beta\le\delta$ and let $g\colon X\to\C$ depend only on
rows below $\beta$. Suppose it is Borel and its law after each
$i<\beta$ at \emph{every} prefix is atomless. There is a closed
relation on triples $(R,z,m)\in\C\times X\times X$, with a Borel
choice $m=T_R z$ for every $R,z$, having the following properties.
\begin{enumerate}
\item For each $R$ the law $\pi_R$ of $T_R z$ for fair $z$ satisfies
$\mu(V)^2\le C\pi_R(V)$ for every clopen $V$, with a common finite $C$.
\item At a related pair $(z,m)$ with all row scalars nondyadic,
$T_R z=m$, and any smaller input has only smaller related outputs
for the same $R$.
\item For almost every $z$ the law of $g(T_R z)$ for fair $R$ has
no atoms.
\end{enumerate}
\end{lemma}

\begin{proof}
When $\beta=i+1$, copy all rows except row $i$, and on that row use
the scalar transformation
\[
              t\longmapsto t+\tfrac12\val(R)t(1-t).
\]
Its derivative is between $1/2$ and $3/2$, and it fixes the endpoints.
Thus its output density from a fair input is at least $2/3$.
For $0<t<1$ the output law as $R$ varies is absolutely continuous
with respect to the fair scalar law. Since $g$ ignores rows above
$i$, the assumption at $i$ gives the last property. The closed
scalar relation, with a fixed Borel choice of expansions, has the
required order property by Section~\ref{sec:marks}.

Suppose now that $\beta$ is a limit. We give the construction and
the two measure estimates separately.

\subhead{Signs on successive blocks}
Choose increasing cuts $a_n$ cofinal in $\beta$, beginning at zero,
as the construction proceeds. At step $n$ choose a sign
$c_n\colon\C\to\{-1,1\}$ determined by a finite prefix of its
argument and a clopen sign $b_n$ on the rows below $\beta$ so that,
writing $p_n=\E[b_n\mid\text{rows }<a_n]$ under fair measure,
\begin{equation}\label{eq:signapprox}
       \mu\{b_n\ne c_n\circ g\}\le 2^{-n-2},
       \qquad \int p_n^2\,d\mu\le2^{-n-2}.
\end{equation}
In fact, assign independent fair signs to the words of length $k$.
The expected squared conditional mean of the sign of the output,
averaged over the early rows, is the probability that two independent
continuations of the same early rows give the same length-$k$ prefix
of $g$. The cross terms for distinct words have expectation zero.
This probability tends to zero by atomlessness and bounded convergence.
Choose $k$ and a coloring with arbitrarily small squared conditional
mean integral. Approximate its pullback by a clopen sign in $L^2$,
using only rows below $\beta$. Conditional expectation is an $L^2$
contraction, which proves both requirements.

Let $J_n$ be the finite set of rows used by $b_n$ at or above $a_n$.
Take $a_{n+1}<\beta$ above all of them and above the $n$th term
of a fixed cofinal sequence. The functions $p_n$ are clopen tables
on the early rows. The sets $J_n$ are disjoint and ordered.

\subhead{Conditional changes of density}
Write $R_n$ for the $n$th bit of $R$ recoded as a fair sign. Copy
rows not in the blocks. Given the earlier \emph{output} rows, transform
the fresh fair rows in $J_n$ to have conditional density
\begin{equation}\label{eq:perturb}
   D_n=1+\epsilon_n R_n(b_n-p_n),\qquad
   \epsilon_n=\frac{1}{4(n+4)}
\end{equation}
relative to fair measure. The density is a positive clopen table
of conditional mean one. Here $b_n$ is evaluated at the proposed
output of the block and the earlier output rows.

For precision, order the finitely many rows of $J_n$ increasingly.
After integrating over the rows of the block still to come, divide
the marginal table through the current row by the marginal table
through the preceding rows. This gives the strictly positive
conditional density $d$ in the single current row. The product of
these successive ratios is $D_n$. View $d$ as a step function on
$[0,1]$ using dyadic intervals, ignoring endpoints in integrations.
Relate the input scalar $s$ and output scalar $t$ by
\[
                        s=\int_0^t d(u)\,du.
\]
The right side is a strictly increasing continuous bijection. Thus a
uniform input gives the prescribed conditional law. Its parameters
use only finitely many earlier output bits and the sign, so the
equation is closed even at ambiguous expansions. Take all equations
and the copying requirements simultaneously. They form a closed
relation, with a Borel choice by successive inversion and a fixed
binary expansion convention on transformed rows. At a reference pair
as in the second assertion, equal earlier inputs force the earlier
outputs, and strict comparison at the first differing row is
preserved. This proves that assertion.

\subhead{Distortion for a fixed tape}
For the transformation stopped after $N$ blocks, its density relative
to fair output is $P_N=\prod_{n<N}D_n$, by successive conditioning.
Under fair measure, conditionally on rows $<a_n$,
\[
                  \E[D_n^{-1}\mid\text{rows }<a_n]\le 1+8\epsilon_n^2 .
\]
Use $(1+u)^{-1}=1-u+u^2/(1+u)$, the zero conditional mean of
$u=D_n-1$ and $|u|\le2\epsilon_n$. Integrating out the last block
first gives
\[
  \int P_N^{-1}\,d\mu\le \exp\!\left(8\sum_n\epsilon_n^2\right)=C.
\]
Cauchy--Schwarz on $V$ with factors $\sqrt{P_N}$ and $1/\sqrt{P_N}$
gives $\mu(V)^2\le C\int_V P_N\,d\mu$. Every clopen event uses only
finitely many rows, so its probability stabilizes. This proves the
first assertion. Averaging $P_N$ over independent signs gives one
at each output. In particular for independent fair $R,Z$ the full
output $T_R Z$ has fair law.

\subhead{Two tapes on the same input}
Let $R,S,Z$ be independent and fair. Set $M=T_R Z$ and $M'=T_S Z$.
Fix a starting index $k$. For $n\ge k$ put
\[
 B_n=\{b_j(M)=b_j(M')\text{ for }k\le j<n\},\qquad v_n=\pr(B_n).
\]
Condition on the signs before $n$ and the input rows below $a_n$.
Then $B_n$ is known and $R_n$ is still fair. From \eqref{eq:perturb},
\[
  \E[R_n b_n(M)\mid\text{past}]=\epsilon_n(1-p_n(M)^2),
  \qquad \E[R_n b_n(M')\mid\text{past}]=0 .
\]
For the first identity integrate $b_n$ times the density, using
$b_n^2=1$, and then average the sign. The second uses independence
of $R_n$ from the other experiment. Multiply by $\ind_{B_n}$ and
subtract. Since $M$ is fair, \eqref{eq:signapprox} gives
\[
 2(v_n-v_{n+1})\ \ge\
 \E\big[\ind_{B_n}R_n(b_n(M)-b_n(M'))\big]
 \ \ge\ \epsilon_n(v_n-2^{-n-2}).
\]
The left side is summable, whereas $\sum_n\epsilon_n=\infty$.
Thus the decreasing $v_n$ tend to zero. The signs disagree infinitely
often almost surely, since $k$ was arbitrary. By \eqref{eq:signapprox}
and the fair marginal laws, the signs agree with the respective
colorings of $g$ at all sufficiently late stages almost surely.
Consequently $g(M)\ne g(M')$ almost surely. Given $Z$, the two
outputs of $g$ are independent with the same conditional law.
Their collision probability would be positive at any atom. Fubini
proves the last assertion.
\end{proof}

\subsection{Induction on the number of rows}

\begin{proof}[Proof of Proposition~\ref{prop:exclude}]
Induct on $\beta\le\delta$ for all Borel functions depending only
on the rows below $\beta$. At zero the sole value of $f$ cannot
have degree $H(x)$ cofinally, by the invariant consequence of
Lemma~\ref{lem:select} and the hypothesis on $H$.

Fix $\beta>0$ and such an $f$. First we remove conditional atoms.
For each $i<\beta$ there is a sequence of fixed tails $t_{i,n}$,
on the rows at and after $i$, such that for almost every $m$,
if $f(m)$ is an atom of the law of $f$ after $i$ at $m_{<i}$, then
\[
                 f(m)=f(m_{<i},t_{i,n})\quad\text{for some }n .
\]
Indeed sample countably many independent fair tails. For each $m$
with this positive probability of a hit, some sample hits almost
surely. The event is Borel by integration of sections, and Fubini
gives the fixed sequence. The maps on the right have already been
excluded by induction. Intersect the countably many resulting cones
and raise the base to avoid the exceptional null sets at all marks.

Replace $f(m)$ whenever it is such an atom at \emph{any} $i<\beta$
by a fixed injective Borel coding of $m_{<\beta}$ as a real. Call
the new map $g$. It agrees with $f$ at any mark that could witness
$f(m)\eqT H(x)$ on the cone just obtained. It has atomless law
after every $i<\beta$ at every prefix. In fact any value with
positive mass under the old law is removed wherever it occurs
at that prefix. The replacement contributes zero mass to any
given value since its code specifies the entire fair row $i$.

Suppose for a contradiction there are cofinally many witnesses.
On a cofinal Borel set fix a class index for a witnessing mark, as
in Section~\ref{sec:marks}. Selection by Lemma~\ref{lem:select}
gives a closed family of nonempty classes $K_v$ for which, at all
sufficiently high $v$,
\[
                m_v=\min K_v\in\ML^v,\qquad g(m_v)\eqT H(v).
\]
Indeed the class is evaluated at the continuous selected real,
which is equivalent to $v$ there.

Take the relation of Lemma~\ref{lem:variation}. Raise the base to
include its closed code and the code of the family. Also ensure
that every mark at $x$ avoids the null set exceptional in the third
assertion of the lemma. This is a fixed Borel null set, detected by
positive collision probability conditional on the input. Fix such a
high $x$. For $R$ outside level one of the universal test over $x$
consider the compact class
\[
       L_R=\{z:\exists m\in K_{x\oplus R}\quad
                         (R,z,m)\text{ belongs to the relation}\}.
\]
Its graph is effectively closed in $x$ by projection. By
Lemma~\ref{lem:transport} with oracle $x\oplus R$, the random minimum
$m_{x\oplus R}$ has a related input random over $x\oplus R$.
Both arrays have only nondyadic rows. By the order assertion of
Lemma~\ref{lem:variation} this input must be the minimum of $L_R$,
and the Borel choice takes it to $m_{x\oplus R}$.

Apply Lemma~\ref{lem:freeze} to $L_R$. There is one mark $z$ at
$x$ with $g(T_R z)\eqT H(x\oplus R)$ on a positive-measure set of
$R$. By steadiness we may intersect with the conull set where
$H(x\oplus R)\eqT H(x)$. This puts positive mass on the countable
degree of $H(x)$, contradicting atomlessness at $z$. The induction
is complete.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:first}]
If $\Id\not\leM H$, Lemma~\ref{lem:steady} gives steadiness on a
cone. Proposition~\ref{prop:capture} now gives countably many Borel
readings. If there were no constant degree on a cone,
Proposition~\ref{prop:exclude} would rule out each reading on a cone.
A common cone contradicts capture. Finally, a constant degree with
representative $c$ cannot compute every sufficiently high input,
since we can join $c'$ to any base. This proves exclusivity.
\end{proof}

\section{Part II. A compact recovery principle}\label{sec:recovery}

Fix $F$ as in Theorem~\ref{th:main}. Take a countable order of rows of type $\delta$
with $F\leM J_\delta$. We can always enlarge $\delta$ to place any specified countable
set of cuts strictly below it. The closed classes, projections and continuous
functions used below can have fixed real parameters. We will choose each countable
family of such objects \emph{before} raising the cone to cover its codes.

\begin{definition}
A set of rows $S$ is \emph{tested} if for cofinally many $x$ there is one mark $m$ at
$x$ with
\[
                         m_i\notin\ML^{F(x)}\qquad(i\in S).
\]
The mark must work for all these rows at once. The empty set always qualifies.
\end{definition}

\begin{definition}\label{def:system}
A \emph{system} consists of a compact set $K\subseteq X$, continuous real functions
$s_j$ on $\C\times X$ and $o_j$ on $\C$, and a partial map $\Gamma$ on $\C\times X$.
Each output bit is specified by disjoint open conditions for its two answers. Put
\[
    R_{x,v}=\left\{u\in K:\
           \forall j\quad |s_j(x,u)-o_j(v)|\le 1/8\right\}.
\]
This is a compact section of a closed relation in $(x,v,u)$.
\end{definition}

\begin{theorem}[Representation]\label{th:rep}
For each tested $S$ there is a countable list of systems such that for every
sufficiently high $x$ one can choose a system on the list, a mark $z\in K$ at $x$ and
a binary sequence $v$ satisfying
\begin{align}
 x\oplus v &\eqT F(x), &
 |s_j(x,z)-o_j(v)| &\le 1/100\qquad(\text{all }j), \label{eq:near}\\
 \Gamma(x,u)&=v &&(u\in R_{x,v}). \label{eq:read}
\end{align}
Moreover, if $u\in K$ differs from $z$ at or before some $i\in S$, then
\begin{equation}\label{eq:sep}
          \exists j\quad |s_j(x,z)-s_j(x,u)|>9/10.
\end{equation}
\end{theorem}

Here $\Gamma(x,u)=v$ means that all its output bits are defined with these values. The
list can depend on $F,\delta,S$. The system, $v$ and $z$ can depend on $x$. One does
not need an effective way of choosing among the systems, which are indexed by natural
numbers. We prove the theorem in Sections~\ref{sec:square}--\ref{sec:finish}.
Before constructing these objects, we give their consequences. This
will also explain the two different tolerances in \eqref{eq:near} and
in the definition of $R_{x,v}$.

\begin{proposition}[Recovery]\label{prop:recovery}
Suppose $S$ is tested and covers the cut $\beta\le\delta$ in the sense that each
$j<\beta$ is at or below some $i\in S$. Then $J_\beta\leM F$.
\end{proposition}
\begin{proof}
Choose a system as above. The true $z$ belongs to $R_{x,v}$ and for every $u$ in this
section and every $j$,
\[
            |s_j(x,z)-s_j(x,u)|\le 1/100+1/8 < 9/10 .
\]
Consequently the projection of $R_{x,v}$ on the entire initial segment before $\beta$
is the singleton $\{z_{<\beta}\}$. As a relation on $(x,v)$ and the projected array
this projection is closed. Its code can be included in a single cone base for the
countably many systems. The unique point can now be read in $x\oplus v$ by searching
for finite certificates excluding each wrong bit. By Lemma~\ref{lem:degree},
\[
                   J_\beta(x)\eqT x\oplus z_{<\beta}\leT F(x).
\]
This uses one program for the whole projection. There is no appeal to an effective
list of the reductions for the individual rows.
\end{proof}

\begin{corollary}\label{cor:limit}
The limit implication \eqref{eq:limit} holds.
\end{corollary}
\begin{proof}
Choose $\delta$ above both $\lambda$ and a jump upper bound. For each $i<\lambda$, the
row $m_i$ of any mark at a high $x$ is computed by $J_{i+1}(x)$. Since $i+1<\lambda$,
this is in turn computed by $F(x)$. Any real computed by an oracle fails the
randomness test relative to that oracle. There are countably many indices. Put the
bases together, so $S=[0,\lambda)$ is tested, and apply
Proposition~\ref{prop:recovery}.
\end{proof}

\begin{corollary}\label{cor:missing}
If $i<\delta$ and $J_{i+1}\not\leM F$, then on a cone, for \emph{every} mark $m$ at
$x$, the row $m_i$ is random over $F(x)$.
\end{corollary}
\begin{proof}
Otherwise the singleton set $\{i\}$ is tested and covers the cut $i+1$.
\end{proof}

\subhead{Guide to the representation proof}
The recovery argument uses only the inequalities and separation.
The partial map $\Gamma$ matters later, even with $S=\varnothing$,
when we need total clopen tables in Section~\ref{sec:clocks}.
Here is how we obtain the three requirements.

\begin{enumerate}
\item Sections~\ref{sec:square} and~\ref{sec:prepare} describe
$F(x\oplus r)$ using a point of the cube. The point is common to
almost all names, and the tested rows give open conditions of
arbitrarily small section measure.
\item Section~\ref{sec:fields} encodes averages of these open
conditions by a fixed point. Two kinds of averages are needed.
One has the right value at every true report. The other controls
the measure of all competing answers at a given test level.
\item Sections~\ref{sec:bend} and~\ref{sec:delay} change the rows
and average along a tree. The resulting functions are continuous
on compact pieces. The change of variables lets us compare two
arrays by varying one row of just one of them.
\item Section~\ref{sec:finish} shows that the averages at a true
mark can be approximated in the output degree. It uses their
separation both to identify the tested initial segments and to
recover the output from any remaining candidate.
\end{enumerate}

\section{Reading one random extension from another}\label{sec:square}

The first step converts pointwise degree equivalences into simultaneous computations
on a large square. We will need a statement both about random joins and about names of
points in the Hilbert cube $\Hil=[0,1]^\N$. A fair tape is a point of $\C$ with law
$\mu$.

\begin{theorem}[Random commutation]\label{th:commute}
For every sufficiently high $x$,
\[
       F(x\oplus r)\eqT F(x)\oplus r
                 \qquad\text{for almost every fair }r.
\]
\end{theorem}

\subsection{Two families of permutations}
View the coordinates of a tape as $\N^2$. Partition $\N$ into $d=4096$ infinite
classes. For each $j<d$ fix an involution interchanging class $j$ and its complement.
Act by this involution in the first coordinate to get $T_j$ and in the second to get
$S_j$. Each $T_j$ commutes with every $S_i$. All preserve fair measure. One may use
computable choices here.

Let $M$ be the average on functions induced by either family. For centered real $f\in
L^2(\mu)$ we have
\begin{equation}\label{eq:contraction}
                           \|Mf\|_2\le \|f\|_2/32.
\end{equation}
To check it, first use functions depending on finitely many bits. For each nonempty
finite set $A$ of coordinates let $\theta_j(A)$ be the fraction of the relevant
coordinate indices in class $j$, counting their occurrences in $A$. Put
$p_j(A)=1+4095\theta_j(A)$. Then $\sum_j p_j(A)=8191$. Writing $\pi_j A$ for the
transformed set, $\theta_j(\pi_j A)=1-\theta_j(A)$. For real $a,b$,
\[
    128ab \le p_j(A)a^2+p_j(\pi_j A)b^2,
\]
by weighting $(64a-b)^2$ and $(a-64b)^2$ by $\theta_j(A)$ and its complement. Use
Walsh coefficients of $f$ at $A$ and $g$ at $\pi_jA$. The empty coefficient of $f$
vanishes. Summing, then applying Parseval and $8191<2d$, gives
\[
          64\langle Mf,g\rangle\le\|f\|_2^2+\|g\|_2^2 .
\]
Take $g=32Mf$ and use density of finite-coordinate functions. In particular, if $\mu
E\le1/32$ and $B(E)$ is the set of $x$ with at least $1/8$ of the $S_i x$ in $E$, then
$\mu B(E)\le \mu E/2$. Indeed the deviation on that event exceeds or equals $1/16$,
and the variance is at most $\mu E/1024$.

\subsection{A large square of correct answers}

\begin{lemma}\label{lem:square}
Fix the above families. There is a countable list of readers $D$, each given by open
bit conditions on a stream and a tape, with the following property. Suppose
$\varphi:\C\to\C$ is Borel, contains the tape itself in its first column, and
\[
             \varphi(gx)\eqT\varphi(x)\quad\text{a.e.}
\]
for each of the indicated permutations. Some reader and some Borel $A$ with $\mu
A>39/40$ satisfy
\[
       D(\varphi(s),t)=\varphi(t)\qquad(s,t\in A).
\]
Here equality means that for every bit precisely the right condition holds. The
conditions can overlap at other arguments.
\end{lemma}

\begin{proof}
Add the identity to the $T$ letters. Use Lemma~\ref{lem:words}
with prefix partitions. The stream contains the starting tape, so
every finite cell of every word image can be found using the fixed
permutations, with no advice about the source. Thus there is a set
$K$ with $\mu(K^c)\le1/60$ and a procedure computing the stream at
$ws$ from the stream at $s$ and the word $w$ whenever $s,ws\in K$.
The procedure returns at most one answer for each bit even on other
inputs. The permutations and their codes are fixed throughout, and
only the finite table varies.

For an arbitrary target, fix a bit $n$ and a prefix cylinder $C$. Write
$\varepsilon_n=2^{-16-n}$. Use all words of a prescribed length in the $d$ nonidle
letters, counting multiplicities. Choose the length so that the frequencies, starting
at a given source, of
\[
              C,\qquad C\cap K\cap\{t:\varphi(t)(n)=b\}
                        \quad (b=0,1)
\]
differ from the true probabilities by less than $\varepsilon_n\mu C$ except on a set
of sources of measure at most $2^{-12-n-1-c(C)-1}$ for each of the three events. Here
$c(C)$ is any injective natural numbering. Such a length depends only on $C,n$ by
\eqref{eq:contraction} applied to powers of the average and Chebyshev's inequality.
The sum of these costs over all $n,C$ and events is at most $3\cdot 2^{-12}$.

On input $\varphi(s),t$ try all prefixes $C$ of $t$. Accept $b$ when successful
answers $b$ from words reaching $C$ have weight greater than $(1-3\varepsilon_n)\mu C$
among all words. These are open conditions. For a good source in $K$ and almost every
$t\in K$ the correct answer is accepted, by density of the true bit event at $t$. The
required density condition on the target is independent of the source. A wrong
acceptance at a good source implies that the frequency of the true bit event in $C$ is
at most $4\varepsilon_n\mu C$, hence its actual mass at most $5\varepsilon_n\mu C$.
For each bit value, the mass of points of its event that ever lie in a cylinder with
conditional mass at most $8\varepsilon_n$ is at most $8\varepsilon_n$. Take the
disjoint first such cylinders. Remove those points for both values and every $n$. The
total measure discarded is at most $1/60+3\cdot2^{-12}+16\sum_n\varepsilon_n<1/40$,
leaving more than $39/40$. The only varying finite advice is the original table, so
the readers come from a countable list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:commute}]
Choose a high $b$. Apply the lemma to $\varphi(s)=s\oplus F(b\oplus s)$. The invariant
degrees of the outputs and $b\oplus s\leT F(b\oplus s)$ give the hypotheses. All the
fixed open conditions of every reader can be coded into the base before $b$ is chosen.
On its large square the reader therefore gives Turing reductions. If both $s$ and
$s\oplus t$ lie in $A$, transfer in both directions. With $x=b\oplus s$ this gives
\[
                         F(x\oplus t)\eqT F(x)\oplus t.
\]
For the reverse direction the stream at $s\oplus t$ already computes $s$ and $t$. Both
$s$ and $s\oplus t$ have the fair marginal law, so the set of pairs with both
memberships has measure at least $2\mu A-1>0$. For some $s$ the desired relation holds
for a positive measure of $t$. It is invariant under finite changes of $t$, so the
zero-one law gives a conull section. Such $x$ are cofinal since $b$ was arbitrary
above the prescribed base. Having a conull section is Borel and invariant in $x$.
Apply Lemma~\ref{lem:select}.
\end{proof}

\subsection{A point common to almost all names}\label{sub:cube}

A \emph{gap name} of $d\in\Hil$ answers every triple $(i,a,b)$ with $a<b$ rational.
The two permitted answers are $d_i\le b$ and $a\le d_i$. All admissible names form a
nonempty compact set. Each name determines a unique point, by rational separation. A
partial continuous map on binary sequences with values in $\Hil$ admits a continuous
lift to gap names on its domain. For each question the strict alternatives $d_i<b$ and
$a<d_i$ give a relatively open cover. Choose the first clopen certificate in a fixed
enumeration. Conversely the point varies continuously with a name by compactness. All
such fixed partial operations can be used at a high input. Only a code for the
relative open answers is needed.

Recall the shifted names of Section~\ref{sec:capture}. Again take $\rho(r)=\val(r)$, a
continuous function of the tape with atomless law. Given $p\in\Hil$, append to $r$ the
comparisons
\[
                         p_j-\rho(r)<q \qquad(j\in\N,\ q\in\Q).
\]
Write $Y(b,p,r)$ for the join of $b$ with this tape and comparison column. A tape is
regular if no equality occurs. For fixed $p$ almost every tape is regular. Allowing
both answers at equality defines a closed relation, including at irregular tapes. A
compatible string determines $p$ uniquely. At regular tapes one can pass continuously
from the point and tape to the comparison column. Here $p$ is the point used to form
the input. The point $d$ below is extracted from the output, and uses gap names.

\begin{proposition}\label{prop:common}
For all high $b$ and every $p\in\Hil$ there is a single $d\in\Hil$ such that for
almost every $r$, putting $y=Y(b,p,r)$,
\begin{enumerate}
\item $F(y)$ computes a gap name of $d$,
\item for \emph{every} gap name $c$ of $d$, $F(y)\leT b\oplus r\oplus c$.
\end{enumerate}
The null set may depend on $b,p$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:square} to $\varphi(r)=r\oplus F(Y(b,p,r))$. The fixed coordinate
permutations and their inverses can be included in the base. At regular tapes,
computing another tape suffices to recode the comparisons whenever the new tape is
regular. Thus the hypotheses hold. It remains to obtain one common point from the
reader $D$ in the lemma, uniformly in the family to which that reader applies.

Call a stream $W$ admissible if it occurs as $\varphi(s)$ with $s\in A$ in \emph{some}
square for this fixed $D$. We construct one continuous function on this subspace.
There is no test for membership in it. On input $(W,t)$ the set of sequences
respecting all open bit answers of $D$ is a closed relation. The condition that all
such responses lie in a given open set is open by compact projection. Inside a square
there is precisely one response.

Start with the indicator $f_0$ of a clopen stream condition. We recursively construct
locally constant integer labels $f_l$ on admissible streams, with the labels in any
given square lying in $\{j,j+1\}$ for some $j$. For each label $k$ choose an ambient
open set agreeing with the fiber of $f_l$ on admissible streams. Let $a_k(W)$ be the
fair mass of tapes forcing a response in that open set, using the universal condition
of the preceding paragraph. This is lower semicontinuous. For $W$ from a square, on
$A$ these events are exactly the corresponding target labels. The available labels at
$W$ are determined by these rules.
\[
     2k\quad\text{if }a_k(W)>3/5,
     \qquad
     2k+1\quad\text{if }a_k(W),a_{k+1}(W)>1/4.
\]
At least one is offered. The masses for the one or two labels sum to at least $\mu
A>39/40$, and any other label has mass at most $1/40$. If neither mass exceeds $3/5$,
both exceed $39/40-3/5>1/4$. Choose an offer by the first clopen certificate. In one
square both $2j$ and $2j+2$ cannot be offered, even at different sources, since their
voting sets would intersect in mass greater than $1/5$ and agree with disjoint labels
on $A$. A constant old label doubles. The new labels are therefore still adjacent, and
the intervals spanned by $2^{-l}f_l$ on a square are nested with lengths at most
$2^{-l}$. The limit is continuous by uniform convergence and common to that square. If
$f_0$ had a fixed value on a subset of $A$ of mass greater than $9/10$, the first step
forces that value after normalization and the limit equals it.

Take these limits as coordinates for the following countable clopen conditions. For a
bit $n$, a value $e$ and a prefix $\sigma$ of length $j$, ask if the length-$j$ source
cell at $W$ times $[\sigma]$ is contained in the open acceptance set for $e$ at bit
$n$. For $t\in A$, the correct condition with $\sigma=t\pref j$ holds on an increasing
set of sources exhausting $A$ as $j$ increases. Some coordinate therefore has value
one. Every corresponding condition for the wrong bit is false throughout the square
and gives value zero. A coordinate greater than $1/2$ suffices to announce the bit.
Consequently \emph{any} name of the point together with $t$ determines $\varphi(t)$
continuously. The point itself has a continuously obtainable name from each admissible
stream. Both operations are fixed for the given reader. One cone base handles the
entire countable list.

Almost every tape reaches $A$ at a regular tape by a finite word in the $S_i$. Indeed
the set never reaching the regular part of $A$ is forward invariant and has measure
below $1/40$. It is contained in its own $B$-set and hence null by
\eqref{eq:contraction}. The starting tape is itself regular almost surely. At regular
endpoints the recoding preserves the degree of the named input and therefore the
output degree. The witnessing word may be used as finite advice. This proves both
assertions with the same $d$.
\end{proof}

\section{Retaining the tested rows}\label{sec:prepare}

The point $p$ in Proposition~\ref{prop:common} will eventually store probabilities.
Its choice must accommodate an index that can be fixed only after $p$ is available. We
therefore prepare all indices at once. Recall that $S$ is tested and $F\leM J_\delta$.
We regard an array as one binary stream by a fixed pairing of row and bit addresses.

\subsection{Minimizing over different names}

Call a comparison column together with its tape as in Section~\ref{sub:cube} a
\emph{shifted name} of $p$, allowing the closed convention at ties. This is a
different representation from a gap name. Write $U_n^a$ for level $n$ of an
oracle-uniform universal randomness test, of measure at most $2^{-n}$.

\begin{lemma}\label{lem:repeat}
For all sufficiently high $b$ and every $p$, some array $m$ is a mark at $Y(b,p,r)$
for almost every $r$. There is also a positive measure set of $r$ on which $m_i$ fails
randomness over $F(Y(b,p,r))$ for every $i\in S$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:select} to the tested condition, fixing a class index cofinally.
Obtain a continuous $w$ and a closed family $H_v$ with nonempty sections. Its minimum
$m(v)$ is random over $w(v)$ and has all the required failures over $F(w(v))$. Also
$v\leT w(v)$ always and $w(v)\eqT v$ eventually. Explicitly, one can first take the
set of successful oracles with the given index and then pull the closed family back
along the winning strategy. This is a Borel selection problem by the minimum
calculation in Section~\ref{sec:marks}.

Fix a high $b$ and arbitrary $p$. Allow $v=b\oplus a$ with $a$ a shifted name of $p$
having tape $r$, subject to
\[
                  \exists c\text{ a shifted name of }p
                         \qquad r\notin U_1^{b\oplus c}.
\]
These choices are compact and nonempty. Fixing any $c$ leaves at least half the tapes,
each with some shifted name. Every allowed tape is regular. For any specified
comparison, equality defines a closed null section in $r$ relative to $b\oplus c$,
because $c$ determines $p$ and $\rho$ has atomless law. The code of this fixed family
of closed relations is available in $b$. A random tape misses each such section.

Minimize in $\bigcup_v H_v$ over the allowed $v$, taking the least array $m$. The
union is compact by projection. At any attaining $v$ we have $m=m(v)$, hence
$m\in\ML^v$. For this $v$ the class of eligible $c$ is nonempty and effectively closed
in $v$. Indeed $a$ determines $p$ uniquely and one can quantify over the compact cube.
The basis argument of Section~\ref{sec:marks} gives such a $c$ with $m\in\ML^{v\oplus
c}$. Since $r\in\ML^{b\oplus c}$, van Lambalgen gives
\[
                   m\in\ML^{b\oplus c},\qquad
                   r\in\ML^{b\oplus c\oplus m}.
\]
The set of tapes at which some allowed $v$ attains $m$ is effectively closed in
$b\oplus c\oplus m$, again by projection. It contains $r$ and has positive measure.
Regularity identifies the witnessing $v$ with $Y(b,p,r)$ at every such tape. Since
$w(v)\eqT v$ there, invariance proves the simultaneous failures.

For almost every fresh $t$, the array $m$ is random over $b\oplus c\oplus t$, and $t$
is regular for $p$. Thus $m$ is random over $Y(b,p,t)$. The original compact union is
effectively closed relative to this last oracle, by decoding $b$ and using the closed
graph for its unique $p$. The whole union is defined without the particular witness
$c$. This proves the mark assertion.
\end{proof}

\subsection{A common datum and closed relations}

A datum is a pair $D=(b,d)\in\C\times\Hil$. Form the open tests
\[
              (D,u)\in V_n
          \quad\Longleftrightarrow\quad
             \forall c\text{ a gap name of }d\quad u\in U_n^{b\oplus c}.
\]
The complementary condition has a compact witness. Every section in $u$ has measure at
most $2^{-n}$, by taking any one name.

Fix $b,p$ as above, use $m$ from Lemma~\ref{lem:repeat} and $d$ from
Proposition~\ref{prop:common}. Then
\begin{equation}\label{eq:allnames}
                        (D,m_i)\in V_n\quad(i\in S,\ n\in\N).
\end{equation}
Indeed, a counterexample $c$ makes $m_i$ random over $b\oplus c$. It remains random
over $b\oplus c\oplus r$ for almost every $r$, hence over $F(Y(b,p,r))$ for almost
every $r$. This contradicts the positive measure conclusion. The choice of a
counterexample would be made \emph{before} taking the conull set.

For a closed relation between compact metric spaces say it \emph{reads} $z$ at $x$ if
its section at $x$ is exactly $\{z\}$. This predicate is Borel in the pair. Require
membership and exclude a second answer at distance at least $1/n$ for all $n>0$. Such
relations compose by compact projection and their singleton sections compose. An
ordinary oracle program supplies a closed relation by requiring agreement with all the
bit answers it gives. At an input where it computes a binary real the section is a
singleton.

For almost all $r$, with $y=Y(b,p,r)$, we have
\begin{equation}\label{eq:readboth}
    F(y)\ \longmapsto\ (b,d),\qquad
    (y,d)\ \longmapsto\ F(y)
\end{equation}
by relations from two fixed countable lists. In the first direction a program outputs
$b$ and a gap name, then the closed relation interprets the name. In the other
direction retain the proof of Proposition~\ref{prop:common}. A program on $y$ supplies
the translated tape $t\in A$. The closed relation requiring agreement with every
announcement from $(d,t)$ has the unique answer $\varphi(t)$. A program on that stream
supplies $F(y)$ by invariance. This exhibits a specific countable family of closed
graphs. An assertion of reducibility from each name separately would leave this step
unproved.

\subsection{Reporting the point}

For almost every $r$ the upper bound and Lemma~\ref{lem:degree} give $F(y)\leT y\oplus
m$. Hence $y\oplus m$ computes some gap name of $d$. On one positive measure set the
same program supplies all comparisons forced by a gap lying strictly on one side of
the relevant coordinate. Fix a cylinder on which this success has conditional
probability greater than $15/16$. Call the program and cylinder together $j$.

For variable $b,p,m$, consider a gap $a<h$ at coordinate $i$. Let $P^+_l$ and $P^-_l$
be the conditional probabilities by stage $l$ of the answers $a\le d_i$ and $d_i\le
h$, respectively, for this program on $Y(b,p,r)\oplus m$. These functions are
continuous in $(b,p,m)$. At any fixed parameter, almost every tape is regular there,
so finite-stage indicators are continuous there for almost every tape. Apply bounded
convergence. Say $j$ \emph{reports} $d$ at $(b,p,m)$ if
\[
   h<d_i\ \Longrightarrow\ \exists l\ P^+_l>15/16,\qquad
   d_i<a\ \Longrightarrow\ \exists l\ P^-_l>15/16
\]
for every question. This is Borel and the chosen $j$ reports $d$ by monotone
convergence. The program need give no particular answers in the overlap.

Here is a continuous finite approximation valid on the entire domain. Begin with
$[L,H]=[0,1]$ at each coordinate. Enumerate all questions and stages. At a step for
that coordinate use
\[
   c^\pm=\max(0,\min(1,16P_l^\pm-14)),\qquad
   u=\min(1,a)-(1-c^+),\qquad v=\max(0,h)+(1-c^-).
\]
Replace the endpoints by
\[
        L'=\min(H,\max(L,u)),\qquad
        H'=\max(L',\min(H,v)).
\]
Even inconsistent data give nonempty nested intervals. At a report they contain $d_i$.
For example, if $a>d_i$ then the negative answer gets probability above $15/16$ at
some stage, so the opposite answer at \emph{every} stage has probability below $1/16$.
Thus $u\le0$. The other bound follows the same way. Rational gaps between two distinct
real numbers now show that the intersection is exactly $\{d_i\}$. In particular a
report is unique. Write $d_l^j(b,p,m)$ for the point of left endpoints at stage $l$.

\subsection{Selection with a prescribed closed constraint}

\begin{proposition}\label{prop:prepare}
Let $L\subseteq\C\times\Hil$ be closed with nonempty sections over every $b$. There
are continuous functions $g:\C\to\C$ and $p:\C\to\Hil$, a fixed $j$, and a closed
family $K_v$ of nonempty compact sets of arrays. Write $b(v)$ for the first column of
$g(v)$. Then $(b(v),p(v))\in L$ for every $v$. For high $v$, $g(v)\eqT v$ and $m=\min
K_v$ is random over $v$. At these inputs $j$ reports a point $d$ at $(b(v),p(v),m)$,
and \eqref{eq:allnames} holds for $D=(b(v),d)$.

Moreover, for every high $x$, almost every $r$ and \emph{every} $v\eqT x\oplus r$,
with the above $m,D$, relations from two fixed countable lists read
\begin{equation}\label{eq:relay}
          F(x)\oplus r\longmapsto D,\qquad
          (x\oplus r,D)\longmapsto F(x).
\end{equation}
Their indices can depend on $x,r,v$.
\end{proposition}
\begin{proof}
For every high $b$ take any $p$ with $(b,p)\in L$. We have just produced $m,d,j$ and
some $y=Y(b,p,r)$ with $m$ a mark at $y$, a report, the tests and both readings
\eqref{eq:readboth}. Such $y$ are cofinal. Fix $j$ cofinally. The predicate on $(y,m)$
asking for the existence of $p,d$ with these properties is Borel. Use the closed
convention for the shifted name in $y$. It determines $p$, and the report determines
$d$. On the compact domain of compatible names we can decode $p$ continuously. For $d$
use the coordinatewise limit of the left endpoints $d_l^j$, which is Borel by
monotonicity, and check all the required Borel conditions at those values. As before
fix a class index cofinally and use Lemma~\ref{lem:select} to obtain $g$ and the
pulled-back family $K_v$. The closed graph for $p$ and compactness give continuity.
Its first-column parameter $b(v)$ is continuous as well.

For the last assertion use Theorem~\ref{th:commute}. On its conull set, for all the
indicated $v$,
\[
              F(g(v))\eqT F(x\oplus r)\eqT F(x)\oplus r .
\]
Precompose the first reading at $g(v)$ with a program computing $F(g(v))$ from
$F(x)\oplus r$. For the second, compute $g(v)$ from $x\oplus r$, keep $d$ from $D$,
apply the reading and then compute $F(x)$ from $F(g(v))$. These compositions over the
program indices are the two lists.
\end{proof}

\section{Conditional probabilities at the selected point}\label{sec:fields}

We specify the constraint $L$ just used. It will supply continuous finite averages and
Borel limiting functions. A key distinction is that evaluation at the chosen minimum
must hold pointwise. Bounds used to exclude competitors can initially have exceptional
null sets.

\subsection{Two lists of functions}
Use the open sets $V_n$ of Section~\ref{sec:prepare}. Also, for each relation $B$ in
the second list in \eqref{eq:relay}, each bit $i$ and value $e$, take the open
condition
\[
        (D,u)\in V_{B,i,e}
           \quad\Longleftrightarrow\quad
        \forall f\in B(u,D)\quad f(i)=e .
\]
Here $B(u,D)$ denotes the response section, which may be empty at arbitrary arguments.
The condition is open by compact projection and is unambiguous at singleton sections.
Write $t$ for an index of either kind of open event.

For a prefix $s$ of length $k$ let $G_{t,s}$ be the open set of $D$ for which
$(D,u)\in V_t$ throughout $[s]$. Fix a compatible metric on the compact datum space
and put
\[
           C_{t,s}(D)=\min(1,k\,\operatorname{dist}(D,G_{t,s}^c)),
\]
using one for an empty complement. These functions are continuous. For $s=u\pref k$
they increase with $k$, vanish off the event and eventually equal one on the event.
For the last property use one cylinder on which $D$ lies in the open set, then use its
positive distance from the complement also at deeper cylinders.

At stage $l$ and parameters $(b,p)$, take every reporting index $j$. Write
$D_l(m)=(b,d_l^j(b,p,m))$. Use all of the following continuous functions on the fair
binary space, where $m$ is viewed as a single stream.
\begin{align}
      m&\longmapsto C_{t,s}(D_l(m)), \label{eq:fieldprimary}\\
      u\oplus m&\longmapsto C_{n,u\pref l}(D_l(m)). \label{eq:fieldsecond}
\end{align}
In the second list $n$ runs over randomness levels alone. Its integral in $u$ is at
most $2^{-n}$ for every $m$.

\subsection{A closed limit of fixed points}

Index the coordinates of $\Hil$ by the reporting index $j$, a function index from the
two lists and a conditioning cylinder. Let $A_{b,l}(p)$ record the conditional means
of these functions on every cylinder. It is continuous by bounded convergence. It has
a fixed point. Use the same finite-cube argument as in Section~\ref{sec:capture}.
Define
\[
             L=\bigcap_{a\ge0}\cl\{(b,p):\exists l\ge a,\ A_{b,l}(p)=p\}.
\]
This set is closed and has a solution over each $b$ by compactness. Apply
Proposition~\ref{prop:prepare} with this $L$ and keep $b(v),p(v),K_v,g,j$ fixed from
now on.

For each function index, the coordinates of $p(v)$ with reporting index $j$ are
consistent conditional means. Each entry is the mean of its two children, a closed
equality at the limit. Take the pointwise upper limit down a branch. Denote the
resulting functions for \eqref{eq:fieldprimary} and \eqref{eq:fieldsecond} by
\[
              P_{t,s}(v,m),\qquad Q_n(v,u,m).
\]
They are jointly Borel and in $[0,1]$. For each fixed $v$, the bounded martingale
theorem gives convergence almost everywhere and in $L^1$. Integration of the limiting
function on any cylinder reproduces the corresponding stored average after
normalization.

\begin{lemma}\label{lem:fields}
These functions have the following three properties.
\begin{enumerate}
\item Whenever $j$ reports $d$ at $(b(v),p(v),m)$,
\[
           \lim_{(w,z)\to(v,m)}P_{t,s}(w,z)= C_{t,s}(b(v),d)
\]
with equality also at $(v,m)$.
\item For each $v$, almost every $m$ simultaneously satisfies, for every $n$,
\begin{align*}
       \int Q_n(v,u,m)\,d\mu(u)&\le2^{-n},\\
       P_{n,u\pref k}(v,m)&\le Q_n(v,u,m)
                        \qquad\text{for a.e. }u\text{ and all }k.
\end{align*}
\item Regard either kind of function as $H(v)$ on its own fair space. For fixed $v,w$,
\[
           v'\longmapsto\langle H(w)-H(v),H(v')-H(v)\rangle
\]
is continuous.
\end{enumerate}
\end{lemma}
\begin{proof}
At a report the nested boxes of coordinate intervals have singleton intersection. For
any neighborhood of $d$, one finite box is contained in it, by compactness. This
inclusion persists on an open neighborhood of the parameters and array, by the closed
graph for the finite box. Thus all sufficiently late approximants at all these nearby
arguments are in the neighborhood. Given an open interval about the proposed value of
$C_{t,s}$, this confines the finite-stage functions to that interval on a parameter
neighborhood times a cylinder about $m$. At a sufficiently late fixed point every
stored average on a subcylinder there is consequently in the closed interval. Shrink
the parameter neighborhood and pass to the closed limit, one coordinate at a time.
Taking the upper limit and then shrinking the interval proves the first assertion. No
avoidance of a martingale exceptional set by $m$ was necessary.

For the second assertion use the secondary coordinates of length $2a$. They give the
means over rectangles of $a$ bits in $u$ and $a$ bits in $m$. Integrating these step
functions in $u$ gives a number at most $2^{-n}$ at every $m$, first at fixed points
and then at the closed limit. For $k\le a$ and stages $l\ge a$, on such a rectangle
the primary cutoff with index $(n,u\pref k)$ is bounded by the secondary cutoff. Hence
the primary mean at length $a$ in $m$ is bounded by this secondary mean at length
$2a$. This too passes to the closed limit. Now use convergence of the countably many
primary martingales and Fubini for the secondary ones. Bounded convergence in $u$
proves the integral assertion.

Finally the integral of $H(v')$ on a cylinder varies continuously with $v'$ by the
stored averages. The fixed factor $H(w)-H(v)$ is an $L^1$ limit of cylinder step
functions. Since $H(v')$ is bounded uniformly by one, the desired correlations are
uniform limits of continuous functions.
\end{proof}

\section{A triangular transformation}\label{sec:bend}

We need to evaluate the secondary function at a row of the true minimum while its last
argument is a competitor. The two arrays will be moved by the same random
transformation. We construct it so that, for a fixed pair, some independent
coefficient moves the desired row while leaving \emph{all} rows of the competitor
unchanged.

\subsection{Distortion and order}
Let $r$ code independent standard uniform scalars $r_{ij}$ for all numerical row
addresses $i$ and integers $j\ge0$. For a row $i$ let $a_i(z)=\val(z_i)$. Enumerate by
$j$ all rational tents
\[
          T_{a,h}(t)=\max(0,\min(t-\max(0,a),\min(1,h)-t)),
\]
each with every one of the following gates. A gate is identically one, or tests
whether a specified bit on an earlier row of the \emph{input} equals a specified
value. Use zero for an invalid earlier-row request. Write $G_{ij}(z)$ for the gate.
Set
\[
   \psi_{i,r,z}(t)=t+\sum_{j\ge0}2^{-i-j-8}r_{ij}G_{ij}(z)T_j(t),\qquad
   \val((M_r z)_i)=\psi_{i,r,z}(a_i(z)).
\]
Here and in the weights $i$ denotes the numerical address. Which rows are earlier is
decided by the well order. The sums converge uniformly and the scalar equations are
continuous in the stream variables. They define a closed relation. Use the fixed Borel
expansions for the notation $M_r z$.

The deviation from the identity has Lipschitz constant at most $b_i=2^{-i-7}$. Hence
each row map is strictly increasing, fixes 0 and 1 and has both Lipschitz constants,
forward and inverse, at most $1+2b_i$. In particular its effect on uniform measure is
bounded both ways by that factor. At random reference points, order comparison holds
as in Section~\ref{sec:marks}.

\begin{lemma}\label{lem:bend}
For every $r$ the law of $M_r z$ on fair $z$ is bounded above by $2\mu$ and below by
$\mu/2$.
\end{lemma}
\begin{proof}
Take a nonnegative bounded Borel function of a finite set of output rows. Resample the
input at the last of these rows in the well order. The other specified outputs are
fixed, as are the gates of the row under consideration. Compare the inner average in
both directions with the average using a fresh fair output row. This removes the row
at cost $1+2b_i$. Induction gives cost at most $\prod_i(1+2b_i)\le\exp(2\sum_i
b_i)<2$. This calculation does not require the set of earlier rows to be finite. Apply
it to clopen indicators, then use regularity.
\end{proof}

\subsection{A separating coefficient}

A regular array has irrational scalar in every row. Suppose $z$ is regular and $w$
disagrees with $z$ somewhere at or before $i$. If the row scalars at $i$ differ, take
a tent positive at $a_i(z)$ and zero at $a_i(w)$ with constant gate. Otherwise an
earlier bit distinguishes the arrays. Use its gate, open only on $z$, and a tent
positive at $a_i(z)$. In both cases resampling the corresponding $r_{ij}$ has no
effect on $M_r w$ and moves $a_i(M_r z)$ affinely with a fixed slope $\eta>0$. No
later gate changes, since it refers to input bits.

Consequently for every nonnegative Borel function $H$ we have
\begin{equation}\label{eq:apart}
 \int H((M_r z)_i,M_r w)\,d\mu(r)
 \le A\iint H(u,M_r w)\,d\mu(u)\,d\mu(r),\qquad A=1/\eta.
\end{equation}
Indeed condition on every other coefficient and change the one uniform scalar to its
affine image. The constant can be arbitrarily large and is fixed only after the pair
and row are specified.

For each fixed parameter $v$, almost every $w$ has the following properties, by
Lemmas~\ref{lem:fields} and \ref{lem:bend} and Fubini. Simultaneously for all $n$,
\begin{equation}\label{eq:secondarysmall}
                \iint Q_n(v,u,M_r w)\,d\mu(u)\,d\mu(r)\le2^{-n}.
\end{equation}
Also for almost every $r$, the secondary function dominates all the primary cutoffs
for that test for almost every $u$. For such a $w$ and \emph{any} regular $z$
differing by row $i$, apply \eqref{eq:apart} to the indicator of a violation. With
$u_r=(M_r z)_i$ it follows that
\begin{equation}\label{eq:domtrue}
             P_{n,u_r\pref k}(v,M_r w)\le Q_n(v,u_r,M_r w)
                              \qquad\text{a.e. in }r,\text{ all }k .
\end{equation}
The good set of $w$ was fixed first. Only the null set in $r$ in this last conclusion
may now depend on $z$. We use this for countably many fixed parameter values.

\subsection{Pulling back the minimum}

Let the full tape be $R=r\oplus t$. For the moment let $v(x,R)$ be \emph{any}
continuous function with $v(x,R)\eqT x\oplus R$ for high $x$ and every $R$. Recall the
family $K_v$ from Proposition~\ref{prop:prepare}.

\begin{lemma}\label{lem:pin}
On a cone of $x$ there is a regular mark $z$ at $x$ such that on a positive measure
set of $R$ the array $M_r z$ is regular and equals $\min K_{v(x,R)}$. At almost every
such $R$ the report, the simultaneous tests and the two readings \eqref{eq:relay} hold
with $m=M_r z$ and with the full tape $R$ in place of the tape in \eqref{eq:relay}.
\end{lemma}
\begin{proof}
Pull $K_{v(x,R)}$ back through the closed scalar relation. This gives a closed family
in $(x,R)$, with its code available at high $x$. For every $R$ the minimum of
$K_{v(x,R)}$ is random over $x\oplus R$ by the choice of $v$.
Lemmas~\ref{lem:transport} and \ref{lem:bend} give a random preimage over the same
oracle. Both arrays are regular. By the order comparison this preimage is the minimum
of the pulled-back class, and the reference output expansion is unique. Restrict $R$
to the nonempty closed complement of $U_1^x$ and use Lemma~\ref{lem:freeze}. It
supplies one mark $z$ with a positive measure set of witnessing tapes.
Proposition~\ref{prop:prepare} applies throughout a conull set, including when $v$ was
chosen as a function of $R$.
\end{proof}

\section{Averaging along a coding tree}\label{sec:delay}

We construct one $v(x,R)$ for Lemma~\ref{lem:pin}. As the path encodes the input and
tapes, we can choose how far out to place the next bit. Averaging over these choices
will give continuous functions on compact sets. We need control at arbitrarily high
randomness levels even after a competitor has been specified.

\subsection{Coding and the error at a step}

A vertex at depth $d$ is a stream with one 1 in each column $h<d$, at position
$\langle j_h,e_h\rangle$, and zeros elsewhere. Here $e_h$ is the encoded bit and $j_h$
is a natural number. The root is zero. For fixed parent $v$ and next bit $e$, the
children $v_j$ converge to $v$ as $j\to\infty$.

Use the bits of $(x\oplus r)\oplus t$ in order. The state records the finite history
and the position reached on $t$, initially 1. For each state and next bit there will
be a finite binary tree with natural numbers at its leaves. Read fair bits of $t$
starting at the recorded position until a leaf is reached, take its label $j$ and
update the position. A redundant first fork with two identical subtrees ensures at
least one bit is consumed. At the start of step $d$ the position is at least $d+1$.
Thus any bit of $t$ used as the next encoded bit is already behind the position. Write
$v_d(x,R)$ for the vertex and $v(x,R)$ for the limit. Each column stabilizes after its
step. These maps are continuous, and for high $x$
\[
                        v(x,R)\eqT x\oplus R\qquad\text{for every }R .
\]
The fixed schedule is available in $x$, and the limit stream allows a search for the
unique 1 in each column. At each fixed depth only finitely many states can occur, even
allowing all $x,R$.

Use an injective numbering $c(E)$ of all pairs $E$ of a state and next bit, including
any unreachable pairs. At depth $d$ set $k=d+c(E)+1$. For one of the functions $H$
from Lemma~\ref{lem:fields}, let
\[
       \Delta_E H=\mathop{\mathrm{avg}}_j H(v_j)-H(v),
\]
where the average uses the random leaf of the finite tree to be chosen. This is a
function of $m$ for a primary index, and of $(u,m)$ for a secondary one. For any
finite list of these functions we can make every $\|\Delta_E H\|_1$ as small as
desired simultaneously. Indeed the shifted vectors $H(v_j)-H(v)$ have $L^2$ norm at
most one, and their inner products with each fixed earlier shifted vector tend to
zero. Pick a sufficiently large power of two $N$, then $N$ indices with all these
pairwise inner products in absolute value below a given $\gamma>0$ in each list. Their
uniform mean has squared norm at most $1/N+\gamma$. A finite fair tree gives exactly
this mean.

Enumerate the primary indices. Put $a_j=3j+4$. Choose the tree at $E$ to give
\begin{equation}\label{eq:drift}
       \|\Delta_E H\|_1\le2^{-3k-4}
\end{equation}
for the first $k$ primary indices and $Q_{a_j}$ for $j<k$. For $j\ge k$ the
unconditional bound on each secondary mean from Lemma~\ref{lem:fields} gives
$\|\Delta_E Q_{a_j}\|_1\le 2\cdot 2^{-3j-4}$, independently of the tree.

For a proposed array $w$, set
\[
  B_E(H,w)=
   \begin{cases}
      \int |\Delta_E H(M_r w)|\,d\mu(r) &\text{for primary }H,\\
      \iint |\Delta_E H(u,M_r w)|\,d\mu(u)\,d\mu(r)&\text{for secondary }H.
   \end{cases}
\]
The integral over $w$ costs at most twice the pre-transformation norm by
Lemma~\ref{lem:bend}. Markov's inequality and a union bound show that, except for a
set of $w$ of measure at most $2^{-k}$,
\begin{equation}\label{eq:valid}
   B_E(H,w)\le2^{-k}
   \quad\text{for the first }d\text{ primary indices and all }Q_{a_j}.
\end{equation}
Indeed the first $2k$ tests in \eqref{eq:drift} cost at most $2k\,2^{-2k-3}$ and the
remaining sum is at most $(2/7)2^{-2k}$. At each depth $d$ the sum of $2^{-k}$ over
the pairs is at most $2^{-d}$. Thus for almost every $w$ there is a depth $d_0$ beyond
which \eqref{eq:valid} always holds. Require also regularity and the good sets of
\eqref{eq:secondarysmall}--\eqref{eq:domtrue} for \emph{every finite vertex}. They are
countably many full measure requirements. Call such a $w$ valid from $d_0$.

\subsection{From state estimates to path averages}

A \emph{selector} $q$ is a rule that uses a fixed finite prefix of $R$ to choose
either one primary index $(t',s)$ or the zero function. In particular the collection
of selectors is countable. Denote the selected function by $P_{q(R)}$ and the
analogous cutoff by $C_{q(R)}$. For any nonempty prefix cylinder $V$ of full tapes
consider
\begin{equation}\label{eq:selector}
            s^d_{q,V}(x,w)
       =\E\big[P_{q(R)}(v_d(x,R),M_r w)\mid R\in V\big].
\end{equation}

\begin{lemma}\label{lem:books}
There are countably many compact sets $K^*$ covering almost every $w$, all valid, such
that on each $\C\times K^*$ the expressions \eqref{eq:selector} converge uniformly for
each $q,V$. Their limits $s_{q,V}$ have continuous extensions to $\C\times X$, with
the extension chosen separately for each compact set. At a tape where $j$ reports $d'$
at $(b(v(x,R)),p(v(x,R)),M_r z)$, the integrand for $w=z$ converges to
\[
                     C_{q(R)}(b(v(x,R)),d').
\]
\end{lemma}
\begin{proof}
First take unconditional means. Restricting a selector to $V$ by setting it to zero
outside and dividing the mean by $\mu V$ handles conditioning. For sufficiently large
depth the selector choice and membership in $V$ are already determined by $r$ and the
part of $t$ behind the current position. At that depth, given $x,r$ and the history
through the current position, the conditional mean of the change in the integrand is
the value of the corresponding $\Delta_E H$ at $M_r w$. To see the freshness
precisely, for fixed $x,r$ partition $t$ according to the prefix ending just before
the next unused bit. All extensions of such a prefix have the same history and current
position. These cylinders are disjoint and exhaustive, and on each one the remaining
bits are fair. The sampling tree therefore gives exactly the designated average, also
for trees of variable leaf depth.

For an absolute bound on the change of the mean sum over possible $E$ and the finite
set of primary indices used by the selector. Drop the indicators of the states and
selector choices \emph{after} taking the conditional mean. Each term then costs at
most $B_E(H,w)$. Once the depth exceeds all these indices and the starting level,
\eqref{eq:valid} gives total cost at most $N_q 2^{-d}$, with $N_q$ the number of
primary choices, increased to one if necessary. This is summable uniformly in $x,w$
with a common starting level.

For each depth, the averages are Borel in $w$ and depend on only finitely many bits of
$x$. There are countably many functions of $w$ to treat. Take compact pieces on which
they are all continuous by the compact approximation in Appendix~\ref{sec:tools},
intersecting with compact cores of the sets with common starting level. We may use
Borel sets of full measure for the countably many almost sure requirements. By taking
countably many such pieces we cover almost every $w$. The uniform limit is continuous
on each piece. To extend it, retract $X$ onto the nonempty compact piece by fixing its
points and sending each minimal cylinder missing the piece to one chosen point of the
piece in its parent cylinder. The retraction is locally constant outside the piece and
continuous on the piece by agreement of increasing prefixes. Compose the limit with
this retraction in the second variable. The last assertion follows directly from the
pointwise conclusion of Lemma~\ref{lem:fields} and convergence of the vertices.
\end{proof}

\subsection{A bound uniform in the selector}

Say $q$ matches $H:\C\to\C$ for event $t'$ if for every $R$ it is either zero or
selects $(t',H(R)\pref k)$ for some $k$.

\begin{lemma}\label{lem:compete}
Fix a piece, $w\in K^*$, $x,V$ and a regular array $z$ differing from $w$ by row $i$.
For every $\varepsilon>0$, for all sufficiently large $j$, \emph{every} selector
matching $R\mapsto(M_r z)_i$ for event $a_j$ satisfies $s_{q,V}(x,w)\le\varepsilon$.
\end{lemma}
\begin{proof}
Let $u_r=(M_r z)_i$ and let $A$ be the constant in \eqref{eq:apart}. Put
\[
               L_{j,d}=\E\, Q_{a_j}(v_d(x,R),u_r,M_r w).
\]
The same conditional calculation, with no selector choice, bounds the change from
depth $d$ to depth $d+1$ by the sum of the absolute drifts evaluated at $(u_r,M_r w)$.
By \eqref{eq:apart} and \eqref{eq:valid} this is at most $A2^{-d}$ for every $j$ once
$d\ge d_0$. At a fixed starting depth $D\ge d_0$, drop the state indicators and sum
over the $N_D$ possible states. Equations \eqref{eq:apart} and
\eqref{eq:secondarysmall} give $L_{j,D}\le N_D A2^{-a_j}$. Hence
\[
                 L_{j,d}\le N_D A2^{-a_j}+2A2^{-D}
                               \qquad(d\ge D).
\]
Choose $D$ first and then $j$ to put the right side below $\mu(V)\varepsilon$. For
every matching selector the primary value at a vertex is bounded by the corresponding
secondary value almost surely by \eqref{eq:domtrue}. This holds at all finite vertices
simultaneously. After restriction to $V$ and normalization, let $d$ tend to infinity
and use Lemma~\ref{lem:books}. The test level was chosen independently of the
selector.
\end{proof}

\section{Recovering the output from continuous averages}\label{sec:finish}

We finish the proof of Theorem~\ref{th:rep}. The remaining choices from countable
lists are one compact piece $K^*$ of Lemma~\ref{lem:books}, a cylinder $V$ and two
closed relations $A,B$ from \eqref{eq:relay}. Fix these choices for the following
definitions.

For $(x,z,f)$ with $z\in K^*$ call $R=r\oplus t$ successful if, writing $v_*=v(x,R)$
and $m=M_r z$,
\begin{enumerate}
\item $m$ is regular and $j$ reports a point $d$ at $(b(v_*),p(v_*),m)$,
\item the datum $D=(b(v_*),d)$ satisfies $(D,m_i)\in V_n$ for every $i\in S$ and $n$,
\item $A$ reads $D$ at $f\oplus R$, and $B$ reads $f$ at $(x\oplus R,D)$.
\end{enumerate}
This event is Borel by uniqueness of the report as in Proposition~\ref{prop:prepare}.
We call the triple a witness if the conditional probability of success in $V$ is
greater than $9999/10000$. This definition allows arbitrary $f$.

For every sufficiently high $x$ there is a choice with a witness $(x,z,F(x))$ and $z$
a mark at $x$. Indeed apply Lemma~\ref{lem:pin} to the coding map of
Section~\ref{sec:delay}. The mark lies in one of the pieces, since it is random over
$x$ and the complement of their union is a fixed Borel null set. Choose one pair $A,B$
that still gives a positive measure event and then use density to find $V$. All the
lists were fixed before passing to this cone.

\subsection{Approximations in the output degree}

Abbreviate $s_{q,V}(x,z)$ by the value of $q$ at a witness. It is the limit of
conditional means of functions in $[0,1]$. At every successful tape these functions
converge to $C_{q(R)}(D)$ by Lemma~\ref{lem:books}. We use the following observation.
If two such sequences eventually differ by less than $1/1000$ pointwise on a set of
conditional probability above $999/1000$, their limiting means differ by at most
$1/500$. This follows by applying the bounded upper Fatou inequality to the absolute
differences. One sequence can also be a constant.

\begin{lemma}\label{lem:stable}
Fix a witness $(x,z,f)$ and a selector $q$. In some neighborhood of $f$, every witness
$(x',z',f')$ with $f'$ in that neighborhood and with the same four choices satisfies
\[
                         |s_{q,V}(x,z)-s_{q,V}(x',z')|\le 1/500 .
\]
\end{lemma}
\begin{proof}
Consider the open condition on $(f',R)$ that for every $D$ in the $A$-section at
$f\oplus R$ and every $D'$ in the section at $f'\oplus R$,
\[
                        |C_{q(R)}(D)-C_{q(R)}(D')|<1/2000 .
\]
It is open by compact projection and continuity of the cutoff with locally constant
selector choice. At $f'=f$ it holds on the entire successful event by the singleton
property. Near $f$ it therefore holds with conditional probability greater than
$9998/10000$, by taking a compact subset of that event. Intersect with the success
sets of both witnesses. This leaves conditional probability greater than $999/1000$.
On this intersection the convergent integrands eventually differ by less than
$1/1000$, proving the assertion.
\end{proof}

Enumerate the selectors as $q_n$. For $h=0,\ldots,256$ take the interior of the set of
streams $f$ such that
\[
      |s_{q_n,V}(x,z)-h/256|\le1/100
                      \qquad\text{at every witness }(x,z,f).
\]
For each $n$ these open sets cover all witness outputs. At one witness round its value
down to a multiple of $1/256$ and use Lemma~\ref{lem:stable}, since
$1/256+1/500<1/100$. Choose $h_n(f)$ by a first clopen certificate. This gives a
partial continuous rule on the witness outputs. Form the binary stream
\[
               v=f\oplus\big(\ind_{\{h_n(f)=h\}}\big)_{\langle n,h\rangle}.
\]
The continuous observation $o_n$ reads the sum of $h/256$ over the flagged positions
$h\le256$ in that column. This definition works even on malformed codes. For the
witness at a sufficiently high $x$ with $f=F(x)$, the open choice rules are available
below $f$ since $x\leT f$ and there are only countably many choices of the four
parameters. Hence $v\leT f$ and $x\oplus v\eqT f$. We have proved \eqref{eq:near} with
$s_n=s_{q_n,V}$.

\subsection{Separating the two answers}

Suppose a Borel $H:\C\to\C$ is continuous at every successful tape, and $(D,H(R))\in
V_{t'}$ at all those tapes. Then some selector matching $H$ for $t'$ has value at
least $499/500$. Indeed choose a length $k$ such that on a set of successful tapes of
conditional probability above $999/1000$ the cutoff $C_{t',H(R)\pref k}(D)$ is one.
This is possible by eventual equality to one, with a strict margin in the success
probability. For each prefix cell of length $l$ select this cutoff if $H\pref k$ is
constant throughout that cell, and select zero otherwise. This always matches. As $l$
grows, continuity at the successful points ensures that on a set still of conditional
probability above $999/1000$ the intended choice is made for a single sufficiently
large $l$. Compare with the constant one in the observation preceding
Lemma~\ref{lem:stable}. Likewise, if the event fails on every successful tape, every
matching selector has value at most $1/500$.

For $i\in S$ take $H(R)=(M_r z)_i$. It is continuous at successful tapes by regularity
of the transformed row, since the scalar varies continuously and its expansion there
is unique. For every level $a_j$ some matching selector therefore has value at least
$499/500$. Given a competitor $w\in K^*$ differing by row $i$, choose $j$ large enough
in Lemma~\ref{lem:compete} to give competing value at most $1/100$ for \emph{all}
matching selectors. The selector just obtained at that level separates by more than
$9/10$. This proves \eqref{eq:sep}.

For a bit $l$ of $f$ take $H(R)=x\oplus R$ and the event $V_{B,l,e}$. The singleton
property gives a matching selector of value at least $499/500$ for $e=f(l)$, and
bounds every matching selector for the other value by $1/500$. If $w\in R_{x,v}$ from
Definition~\ref{def:system}, then
\[
                        |s_{q,V}(x,z)-s_{q,V}(x,w)|
                            \le 1/100+1/8 < 1/5
\]
for every $q$. Consequently $f(l)$ is exactly the value $e$ for which some matching
selector has value greater than $1/2$ at $(x,w)$.

\subsection{The disjoint open answers}

The last criterion is open in $(x,w)$. Indeed the matching condition for a fixed
selector and the stream $x\oplus R$ is open in $x$, by the finite prefix conditions
and compactness of the tape space. The strict inequality is open by construction.
Require an answer stream to agree with every bit announced by this criterion. This is
a closed relation that reads $f$ at all the indicated $(x,w)$. Compose with the closed
relation of one program computing $v$ from $f$. Include every possible program index
in our countable list.

For each bit, take the open conditions that every response of this composite has value
zero, respectively one. Replace them by disjoint open subsets by using increasing
clopen cores exhausting each condition. Announce a bit if it belongs to its core at
some stage and the opposite condition has not entered its own core at that stage.
Monotonicity forbids simultaneous announcements. Wherever the section is the singleton
$\{v\}$, precisely the desired answer is announced. These conditions give $\Gamma$ and
\eqref{eq:read}. The choices of compact piece, cylinder, two relations and last
program exhaust the list of systems. This completes the proof of
Theorem~\ref{th:rep}.\hfill$\square$

\section{Time bounds and continuous readings at a missing jump}\label{sec:clocks}

For the rest of the proof fix $\alpha$, put $\theta=\alpha+1$ and suppose
\begin{equation}\label{eq:missing}
                  J_\alpha\ltM F,\qquad J_\theta\not\leM F .
\end{equation}
Choose a countable order $I>\theta$ giving an upper jump bound for $F$. We now use a
mark at $w$ written in either of the forms
\[
         m=(a,b,t)=(a_0,t),\qquad
         a=m_{<\alpha},\quad b=m_\alpha,\quad a_0=m_{<\theta}.
\]
Put $A=w\oplus a$, $D_w=w\oplus a_0$, $f_w=F(w)$. Thus $A\eqT J_\alpha(w)\leT f_w$ on
a cone. The invariant Borel property $F(w)\leT J_\alpha(w)$ fails on a cone by
strictness and Lemma~\ref{lem:select}. Thus $A\ltT f_w$ there. We call the rows in
$[\theta,I)$ the remaining rows.

\subsection{Bounding partial computations}
\begin{lemma}\label{lem:clock}
For every sufficiently high $w$ and every mark of this fixed order, there is a total
$D_w$-computable integer function $L$ which bounds all the defined values of a fixed
universal partial $f_w$-computable integer function $U$,
\[
                       U^{f_w}(j)\downarrow
                       \quad\Longrightarrow\quad U^{f_w}(j)<L(j).
\]
The universal function codes the program and its arguments in $j$.
\end{lemma}
\begin{proof}
By Corollary~\ref{cor:missing}, $b\in\ML^{f_w}$. Its scalar value is left-c.e.\ in
$A$, that is, an increasing limit of $A$-computable rationals $b_s$. Indeed take the
least possible values in the finite clopen approximations to its closed section. For
each $j$ where $U^{f_w}(j)$ converges to an integer $s$, mark the length-$(j+2)$
cylinder corresponding to the dyadic cell of $b_s$ at that precision, with fixed
terminating conventions. These are uniformly $f_w$-enumerable open events, since
$A\leT f_w$, and the geometric tail bounds apply even on partial inputs. Except for
finitely many $j$ the true $b$ is not in a cylinder thus marked. The stage at which
the length-$(j+2)$ cell first agrees with that of $b$ can be found using $D_w$. It
exists by nondyadicity and the cell cannot change afterwards. For all but finitely
many convergent inputs the returned value $s$ is strictly below this stage. Finitely
many corrections to the stage function as integer constants give $L$.
\end{proof}

\begin{lemma}\label{lem:time}
At such a $w$, given any $D_w$-computable sequence of finite integer bounds $M_h\ge1$,
there are strictly increasing $D_w$-computable positions $k_h$, $h\ge0$, with the
following property. Almost surely on a fair tape $R$, for all sufficiently large $h$,
for all programs $e\le h$ and all $n<M_h$,
\[
  \Phi_e^{f_w\oplus R}(n)\downarrow
    \ \Longrightarrow\
  \text{it answers in fewer than $k_h$ steps with tape use below $k_h$.}
\]
The positions may also be required to exceed a given $D_w$-computable sequence.
\end{lemma}
\begin{proof}
Use tape positions starting at zero. For $e\le h$ and $n<M_h$, the event of an answer
in fewer than $k$ steps using tape bits strictly below $k$ is clopen, with measure a
rational computable in $f_w$. Take an integer $d>2^{2h}(h+1)M_h$. For each $0\le j<d$
consider the partial $f_w$-search for a $k$ at which this measure exceeds $j/d$. Bound
all their defined answers by Lemma~\ref{lem:clock}, for this finite group of
arguments. We can form the indices from the specific integers in $D_w$. The sequence
of groups need not be computable in $f_w$. Taking $k_h$ above the resulting bounds
misses at most $1/d$ of the converging probability for each computation, by the strict
grid comparisons and monotonicity in $k$. The total probability missed at step $h$ is
at most $2^{-2h}$. Borel--Cantelli proves the assertion, and enlargements of the
positions preserve it.
\end{proof}

In particular the guesses made at stage $k_h$ for any one program computing a binary
real from $f_w\oplus R$ are eventually correct through $M_h$ bits even if the tape
from position $k_h$ onward is replaced arbitrarily. The quantifier over programs
permits the successful index to be chosen after seeing $R$.

\subsection{A total reading and its first decay bound}

Given clopen tables on the remaining product, let $H$ be their binary output and
$y=H(t)$ their true value. Define
\begin{equation}\label{eq:weight}
    W_\beta(n)=\pr_u[H(t_{<\beta},u)\pref n=y\pref n],
                              \qquad \theta\le\beta\le I .
\end{equation}
Here we fix the actual remaining rows below $\beta$ and resample the suffix fairly.
These probabilities decrease weakly in $n$. We impose no monotonicity in $\beta$.

\begin{proposition}\label{prop:initial}
For each sufficiently high $w$ there are a mark of order $I$, total clopen tables $H$
computable in $D_w$, with $y\leT f_w$, and a strictly increasing $D_w$-computable
function $B$ such that for all sufficiently large $j$,
\begin{equation}\label{eq:initial}
                 n\ge B(j)\quad\Longrightarrow\quad W_\theta(n)\le2^{-j}.
\end{equation}
\end{proposition}
\begin{proof}
Use Theorem~\ref{th:rep} for $S=\varnothing$ and take its system, mark $m=(a,b,t)$ and
code $v$ at $w$. In particular $w\oplus v\eqT f_w$, so $v\not\leT A$. Let $\R$ be the
closed relation with sections $R_{w,v}$.

First, the section $R_{w,v}$ at the fixed earlier rows $a$ is null in the remaining
variables $(b',t')$. Otherwise take a cylinder in these variables on which the
relative measure exceeds $1/2$. The reader $\Gamma$ with $w,a$ fixed answers $v(j)$ on
more than half that cylinder for each bit $j$. Its answers are disjoint open events.
Strict majority is recognizable from below by enumerating finite unions of cells. With
the cylinder as finite advice this gives $v\leT A$, a contradiction.

Let $\R_k$ be the clopen union of the product cells of length $k$ meeting $\R$ in the
three variables $(w,v,m)$, and $U_{j,k}$ the clopen union of the length-$k$ cells in
$(w,m)$ contained in the open answer-one set for bit $j$. Thus $\R_k$ decrease to $\R$
and $U_{j,k}$ increase to the corresponding open sets. All these tables can be fixed
for the countable list before raising the cone.

Using $w\oplus v$ find the first $k$ with $v(j)=0$ or
\[
         \forall u\quad (w,v,u)\in\R_k
                              \ \Longrightarrow\ (w,u)\in U_{j,k}.
\]
The test is finite. For $v(j)=1$ compactness gives termination since the
counterexample sets decrease to the empty set. Lemma~\ref{lem:clock} gives a bound
$l(j)$ on these answers computable in $D_w$. For a full array $u$ set
\[
    T(u)(j)=\ind_{U_{j,l(j)}}(w,u),\qquad
    H^*(u)=T(u)\oplus\big(\ind_{\R_j}(w,T(u),u)\big)_{j\ge0}.
\]
Then $T(m)=v$, by disjointness in the zero case, and $H^*(m)=v\oplus1^\infty\leT f_w$.
The tables are total and clopen since each flag uses just finitely many of the
preceding type of computations. Fix the initial rows $(a,b)$ to obtain $H$. Agreement
with $H^*(m)$ through $2k+2$ bits forces $(w,v,u)\in\R_k$, since the flag at $k$ is
one and the first $k$ bits of $T(u)$ agree with $v$.

Using $A\oplus v$ find the first $k_j$ making the measure of $\R_{k_j}$ at $(w,v,a)$
at most $2^{-2j}$. This search terminates by nullity. Again apply
Lemma~\ref{lem:clock} to obtain a strict $D_w$-computable bound $l'(j)>k_j$. The set
of $b'$ for which the section in $t'$ has measure greater than $2^{-j}$ has measure at
most $2^{-j}$ by Markov's inequality. These events are uniformly effectively open in
$A\oplus v\leT f_w$. Thus the true $b$ avoids them eventually. Take a strictly
increasing $D_w$-computable majorant $B(j)$ of $2l'(j)+2$. Agreement at length $n\ge
B(j)$ forces membership in $\R_{k_j}$, giving \eqref{eq:initial}.
\end{proof}

\section{Transferring probability bounds through the cuts}\label{sec:plan}

Continue under \eqref{eq:missing}. The estimates below will hold on a cone for every
mark of the chosen order and all tables $H$ and integer sequences $B$ computable in
$D_w$ with $H(t)\leT f_w$. In their statements $B$ can be arbitrary. It will have
property \eqref{eq:initial} when we apply them. Each $H\pref n$ comes with a specified
finite support of remaining rows, obtained from its finite tables.

\subsection{The requests}

Use the interval of cuts $[\theta,I]$ in the ordinal order. A cut strictly below $I$
is also the position of a remaining row. Supply a positive injective numbering
$j(\xi)$ of these rows, equal to one plus their numerical addresses. Include branch
information, predecessor, successor and comparison tables for this fixed countable
order in the cone base.

A call $(\beta,r,N)$ with $r,N\ge1$ returns a length $n\ge N$. It requests the bound
$W_\beta(n)\le2^{-r}$. Give calls consecutive positive identifiers $i$ \emph{on
entry}, before any children. Keep one finite set of committed rows. The procedure is
repeated, starting with empty commitments and using root $(I,1,1)$ each time. After
root number $k$, starting at $k=0$, commit the row of numerical address $k$ if it is a
remaining row. Include this copying step even when it makes no change.

\subhead{Initial cut}
For $\beta=\theta$ return $\max(N,B(i+r))$. Make no commitments.

\subhead{Successor}
For $\beta=\xi+1>\theta$ call
\[
                    (\xi,\ r+4i+4j(\xi),\ N)
\]
and return its answer. Record the successor instruction with its identifier, cut,
exponent and returned length. The successor itself makes no commitment.

\subhead{Limit}
For $\beta=\lambda>\theta$ start a group with identifier $i$, and use the constants
\begin{equation}\label{eq:constants}
       s=i+r+10,\quad e=2^{-r},\quad
           \delta_*=2^{-4s},\quad K=2^{6s}.
\end{equation}
Set $n_0=0$. For $l=1,\ldots,K$ do the following in sequence.
\begin{enumerate}
\item Take the maximum of $\theta$ and all committed rows below $\lambda$. Let
$\rho_l$ be its successor, and $\gamma_l=\rho_l+1$. Both are strictly below $\lambda$.
\item Call $(\gamma_l,r+3,\max(N,n_{l-1}+1))$, obtaining $n_l$.
\item Issue a trial of group $i$ with $(\rho_l,\gamma_l,n_l)$. Commit $\rho_l$ and
every remaining row below $\lambda$ in the support of $H\pref n_l$. Retain all earlier
commitments.
\end{enumerate}
Return $n_K$.

\subsection{Why the reserved row stays fresh}

Every subcall has smaller cut and all branching is finite. Well-founded induction
proves that each tree terminates. It also proves that any row newly committed within a
call of cut $\beta$ is strictly below some cut strictly below $\beta$. In a limit call
this holds for its own actions by the limit property. For the subcalls it follows from
the same assertion at their smaller cuts. At a successor there is just the recursive
call. In particular during the recursive call at $\gamma_l=\rho_l+1$ every new
commitment is \emph{strictly below} $\rho_l$. Thus when trial $l$ actually occurs,
$\rho_l$ is still strictly above every committed row below $\lambda$, even accounting
for other groups.

There are two lists. In the first, indexed by call identifier, we read successor
instructions, with blanks at other calls. In the second, indexed by chronological
position, we read all trials and copying steps. A group can be interrupted by groups
of other sizes and at other limits. Every row is eventually committed by the copying
steps at the latest. Every tree, every specified position of either list and every
finite initial portion of a list are locally constant in the table codes and the
sequence $B$. Indeed at any such argument only finitely many calls are needed, and
each inspects only finitely many entries. The blank steps guarantee this even with no
limit trials. Thus there is a fixed code for these discrete operations. No probability
evaluated at the actual unknown array is consulted.

\subsection{The two estimates}

\begin{proposition}[Successor transfer]\label{prop:successor}
For all sufficiently high $w$, for every mark and all $H,B$ as at the beginning of
this section, every sufficiently late successor instruction satisfies
\begin{equation}\label{eq:successorest}
        W_\xi(n)\le 2^{-r-4i-4j(\xi)}
              \quad\Longrightarrow\quad W_{\xi+1}(n)\le 2^{-r}.
\end{equation}
\end{proposition}

\begin{proposition}[Limit transfer]\label{prop:limits}
With the same quantifiers every sufficiently late limit group satisfies
\begin{equation}\label{eq:limitest}
       \big(\forall l=1,\ldots,K\quad W_{\gamma_l}(n_l)\le e/8\big)
                     \quad\Longrightarrow\quad W_\lambda(n_K)\le e.
\end{equation}
\end{proposition}

Here a sufficiently late instruction or group means one above a single threshold in
the call identifiers, for each entire list with the data fixed. The cut, length,
exponent and group size may all vary above that threshold.

\begin{proof}[Derivation of the successor implication from the estimates]
Take $w$ on a common cone with Proposition~\ref{prop:initial} and choose its mark,
reading and rate. In a sufficiently late tree every identifier exceeds both transfer
thresholds and the initial threshold in \eqref{eq:initial}. All leaf requests hold by
\eqref{eq:initial}, using $i+r\ge r$. At a successor the child's conclusion is the
hypothesis of \eqref{eq:successorest}. At a limit the children give all the premises
of \eqref{eq:limitest}, since $2^{-r-3}=e/8$. Induction gives $W_I(n)\le1/2$ at the
root. But resampling an empty suffix gives $W_I(n)=1$ for every $n$. This contradicts
\eqref{eq:missing}.
\end{proof}

\section{Fixing the input while the instructions vary}\label{sec:timed}

We give a common reduction for Propositions~\ref{prop:successor} and
\ref{prop:limits}. If either proposition fails, then cofinally many inputs admit one
mark and one choice of tables and rate for which the relevant implication fails at
arbitrarily large identifiers. This repeated failure is Borel in the codes and array.
Indeed, any one tree is locally constant in the codes, and at a fixed finite length
each weight is determined by finite tables and bits. This leaves only countable
quantification.

\subsection{Selection and the first minimum}

There are cofinally many $w$ with a mark and codes witnessing repeated failure. Fix
indices for the programs giving the tables $H$ and sequence $B$ from $w\oplus
m_{<\theta}$, and for the closed class giving the mark, on a cofinal set. Totality,
repeated failure and $H(t)\leT F(w)$ are Borel conditions there.
Lemma~\ref{lem:select} gives a continuous $g$ and a closed family $K_v$ of full arrays
whose minimum $m(v)$ is random over $g(v)$, with these failures at $w=g(v)$, and
$g(v)\eqT v$ on a cone. These are new choices local to this argument.

Take $x$ high and write $v=x\oplus R$. Pool the classes $K_{x\oplus R}$ over $R\notin
U_1^x$. By Lemma~\ref{lem:freeze} the minimum $m^0$ of the pool is a mark at $x$.
Write $a^0=m^0_{<\theta}$, $d=x\oplus a^0$ and let
\[
   P=\{R\notin U_1^x:\ \exists m\in K_{x\oplus R}\quad m_{<\theta}=a^0\}.
\]
This is a nonempty effectively closed set in $d$. For every $R\in P$ the minimum
$m(x\oplus R)$ has this same initial segment. A smaller one contradicts the pooled
minimum, and a larger one contradicts the minimum in its own section. We can therefore
obtain the table and rate codes at these tapes from $d\oplus R$ using the fixed
programs with $g(x\oplus R)$ and $a^0$.

\subsection{Knowing the next task before a designated bit}

For the successor list, slot $h$ is call identifier $h$ and its report includes the
tables through the requested length. For the group list, slot $h$ is chronological and
its task includes the trial data, the current word table and the prefix length from
the preceding trial of that group. Unused slots are blank. For each $h$ the
computation of the task is a partial oracle procedure in $d\oplus R$ that is total for
$R\in P$. Indeed it uses only a finite portion of the sequence of trees described in
Section~\ref{sec:plan}, built from the fixed program indices above.

We need a uniform finite amount of tape information at each $h$, with a bound
available in $d$. Run this procedure on finite strings of tape bits, stopping a
simulation if it asks for a bit outside the string. Enumerate in $d$ all resulting
cylinders on which it returns a task. Their union contains $P$. To find a finite
subcover, enumerate also the cylinders of the open complement of $P$, and wait until
finitely many cylinders of both kinds cover $\C$. This search terminates by
compactness, and coverage by a finite union is decidable. Choose $M_h\ge1$ strictly
greater than all the prefix lengths and all the requested word lengths in this finite
list. This gives a $d$-computable sequence. On the tape cell of length $M_h$ about any
member of $P$ every completion gives the correct task. On the other cells one can use
the same finite list with a default blank, obtaining a total rule for all tapes.

Apply Lemma~\ref{lem:time} at $x$ with mark $m^0$. It gives increasing positions
$k_h>M_h$ computable in $d$. For all tapes define the report at slot $h$ using the
tape truncated strictly before $k_h$ and completed with zeros. This agrees with the
true task on $P$. On almost every tape in $P$, for its true reading $y_R$,
\[
       y_R\leT F(g(x\oplus R))\eqT F(x\oplus R)\eqT F(x)\oplus R
\]
by Theorem~\ref{th:commute}. Thus some program, simulated at the positions $k_h$ with
oracle $F(x)\oplus R$, gives the correct word at all sufficiently late slots. At any
slot define the guessed bits using a default zero on failure. Both report and guess
depend only on $R\pref k_h$. The program may depend on $R$. The time bound is
simultaneous for all its possible indices in the eventual sense of
Lemma~\ref{lem:time}.

\subsection{Pullback and a second minimum}

For each $R\in P$, we will specify a transformation of the remaining rows, from inputs
$z$ to outputs $t^*$. Its parameter is computable from $d\oplus R$, including the
position code. Its graph with binary ambiguity allowed will be effectively closed
relative to these data, jointly in $R$. Two additional requirements are as follows.
\begin{enumerate}
\item Each random output over $d\oplus R$ has a related input random over that oracle.
\item For regular reference input and output, a strictly earlier input has strictly
earlier output, and the specified Borel choice at the reference input gives the
reference output.
\end{enumerate}

For clarity, the suffix randomness here is ordinary product randomness with the fixed
coordinates removed. Van Lambalgen gives it for the suffix of $m(x\oplus R)$ over
$d\oplus R$ since the full array is random over $x\oplus R$ with initial segment
$a^0$. Conversely a random input suffix over $d\oplus R$ joined to this same initial
segment is random over $x\oplus R$. Equivalently, when working with full arrays,
complete the omitted positions by independent random bits and then discard them. The
chosen transformation on the suffix may use the frozen rows as parameters.

For each $R\in P$, pull the $a^0$-section of $K_{x\oplus R}$ back through the relation
and restore $a^0$. This is a nonempty compact class. Its minimum is random over
$x\oplus R$ by the two requirements, since a random preimage of the selected minimum
must be the least point of this pullback. Minimize over the whole compact family on
$P$ once more. At any attaining tape the resulting full array $z^0=(a^0,z)$ is the
minimum in that section. The tape is random over $x$, hence $z^0$ is random over $x$
and the tape is random over $x\oplus z^0$ by van Lambalgen. The set of attaining tapes
is effectively closed in $x\oplus z^0$ because $d$, and hence the position code, is
available there. Thus it has positive measure. This last argument accounts for the
additional parameter in the second minimization.

We have now fixed a \emph{single} input $z$. On a positive measure set of tapes the
transformed array is the selected minimum in its remaining rows, is random over
$d\oplus R$, has arbitrarily late failures and admits eventually correct guesses. It
suffices to rule this out for almost every unrestricted tape at this fixed input,
simultaneously for all program indices. The two transformations that follow will be
used separately, under the corresponding hypotheses of cofinal failure.

\section{Successor transfer by an affine map}\label{sec:one}

Assume Proposition~\ref{prop:successor} fails and apply Section~\ref{sec:timed} to its
list. For each remaining row with numerical address $j$ use the tape stream
\[
                   s_j(l)=R(k_{\langle j,l\rangle}),\qquad l\ge0,
\]
where $\langle j,l\rangle\ge l$. These streams are independent fair sequences on an
unrestricted fair tape. Let $\eta_j=2^{-j-2}$. With scalar notation require
\begin{equation}\label{eq:slide}
                 t_j^*=\max(0,\min(1,(1+\eta_j)z_j-\eta_j s_j)).
\end{equation}
Use either expansion in this closed relation and copy the initial rows. For example, a
compact formulation also allows the positions to be given by a binary table. Whenever
that table flags position $p$ for index $n$, require stream bit $n$ to equal $R(p)$.
Project out the stream. The actual position code forces exactly the desired stream.

At a regular reference pair the output is interior. A strictly smaller input in the
first differing row therefore gives a strictly smaller output even if clipped at zero.
For pullback of randomness use the right inverse on scalars,
\[
                          z_j=(t_j^*+\eta_j s_j)/(1+\eta_j).
\]
On fair output the law of this input coordinate is bounded above by $1+\eta_j$ times
uniform measure. The product of the costs over any finite set is bounded by
$\exp(\sum_j\eta_j)<3$. This gives the corresponding bound for every open input event
by increasing clopen approximation. Thus the outputs all of whose preimages lie in a
given open set have measure at most three times its measure. Compact projection as in
Lemma~\ref{lem:transport} gives the required random input. Hence the second
minimization in Section~\ref{sec:timed} applies.

Fix that common input and a program number. For a successor report at $h=i$ concerning
row address $j$, and its guessed word $\sigma$ of length $n$, let $U$ be the clopen
event on output arrays that the probabilities of this \emph{specified} word satisfy
\[
              W_\xi^\sigma\le 2^{-r-4h-4(j+1)},\qquad
              W_{\xi+1}^\sigma>2^{-r}.
\]
Here $W_\beta^\sigma$ is as in \eqref{eq:weight} with the right side of the prefix
equality replaced by the specified word $\sigma$, using the reported tables. For an
absent instruction or a different row take the empty event. Given all other rows, the
section of $U$ in row $j$ has fair measure at most $2^{-4h-4(j+1)}$. In fact the first
probability is unchanged by replacement of row $j$ and is the average over that row of
the second probability. Use Markov's inequality.

The row and the word in this calculation can depend on the tape. To account for this,
for each possible $j$ resample its entire stream independently while keeping the rest
of the tape fixed. The new tape is still fair. Only the first $h$ bits of the fresh
stream can affect the report or guess made before $k_h$, since $\langle j,l\rangle\ge
l$. Thus at most $2^h$ clopen events need be considered. All the other transformed
rows are fixed. At fixed $z_j$, the interior part of the distribution in
\eqref{eq:slide} under a fresh stream has density at most $\eta_j^{-1}$. Apply this
bound to the whole stream for each of those possible events, allowing overcounting.
The probability of a hit with interior output at $j$ is at most
\[
                  2^h\,2^{j+2}\,2^{-4h-4(j+1)}
                          \le 2^{-(h+j+1)}.
\]
This bound holds after integrating over the original tape. Summing first in $j$ and
then in $h$ shows that almost surely only finitely many hits occur, simultaneously for
each program number.

On the positive measure set from Section~\ref{sec:timed}, all witness outputs are
interior and a program gives eventually correct words. Every sufficiently late failure
of \eqref{eq:successorest} would therefore yield a hit. This rules out arbitrarily
late failures. This proves Proposition~\ref{prop:successor}.\hfill$\square$

\section{Limit transfer by predicting signs}\label{sec:many}

Assume now that Proposition~\ref{prop:limits} fails. Use Section~\ref{sec:timed} for
the chronological list, keeping all groups on a single tape. We develop a change of
variables for fixed $R\in P$. Its measure cost will be quadratic in the size of each
change. On the other hand the probability that the two possible signs give detectably
different results will be \emph{linear} in that size. The different exponents in
\eqref{eq:constants} exploit this distinction.

\subsection{The experiment at one trial}

Process the chronological list from the input array $z$. A row is assigned once, at
its first commitment. Keep the result at all subsequent steps. At a copying step, copy
any newly committed row. At trial $l$ of group $i$, in slot $h$, use the constants
$s,e,\delta_*,K$ of \eqref{eq:constants} and let $H_l=H\pref n_l$. Abbreviate
$\rho_l,\gamma_l$ by $\rho,\gamma$. For this trial call the rows at or above $\lambda$
the final rows. The fresh block $J$ consists of the support rows of $H_l$ in
$[\gamma,\lambda)$. All are still uncommitted by the reservation property. The
sampling row $\rho$ is fresh as well. The support of $H_{l-1}$ below $\lambda$ is
already committed strictly below $\rho$. Starting the group with an empty word covers
$l=1$.

For the assigned outputs $t^*$ define the distribution of the old word
\begin{equation}\label{eq:oldweight}
                 Q(b)=\pr_{v'}[H_{l-1}(t^*_{<\lambda},v')=b].
\end{equation}
Only the committed part of $t^*_{<\lambda}$ is used here. Resample \emph{all} final
rows, including any previously committed by other groups. Copy $\rho$ and use its bits
as a fair array in place of $v'$ to select an old word $b$. Only finitely many bits
are needed. Copy all other newly committed rows below $\gamma$.

For a proposed fresh block $u$, let $G(u)$ be the length-$n_l$ extension $a$ of the
selected $b$ for which
\begin{equation}\label{eq:majority}
              \pr_{v'}[H_l(t^*_{<\gamma},u,v')=a]>Q(b)/2 .
\end{equation}
Unused rows need no values. Set $G(u)=\bot$ if there is no such extension. There is at
most one since the probabilities for extensions sum to $Q(b)$ at every $u$. Here we
use both that the word tables are prefixes of the same reading and that the old word
ignores the fresh block.

Call an ordinary word small if it has probability at most $1/4$ under $G$ on the fair
fresh block. Exclude $\bot$ from this definition. If the total probability of small
words is below $1/2$, copy the fresh block. Otherwise choose a set $S_0$ of small
words of total probability $p\in[1/4,1/2]$ by accumulating their positive
probabilities in a fixed order until reaching $1/4$. The choice uses just the
distribution. Write $E=\{u:G(u)\in S_0\}$. With $c=R(k_h)$, give the fresh output
block conditional density
\begin{equation}\label{eq:tilt}
                    D_c=1+(2c-1)\delta_*(\ind_E-p)
\end{equation}
relative to fair measure. The density has mean one and lies between $1-\delta_*$ and
$1+\delta_*$. In this case we say that a comparison is available at an input block if
using the two signs at the same input, with all earlier data fixed, produces two
different values of $\ind_E$.

To realize \eqref{eq:tilt}, take the fresh rows in well order. For each row divide the
partial average of $D_c$ through that row by its partial average before the row,
averaging in both cases over the still unassigned block coordinates. This gives the
conditional density given earlier outputs. Equate the integral of this density up to
the output scalar with the input scalar. This integral is a strictly increasing
continuous function from $[0,1]$ onto itself. Indeed the density is a positive step
function whose parameters depend on finitely many bits of earlier output rows. The
conditional densities telescope to $D_c$. The equations allow inversion at the output
by those same integrals. At regular input rows the original input bits are recovered,
since the scalar expansion is unique there.

\subsection{Two orders of calculation}

For the order of the minimum, use the \emph{row order}. The assignment at a row uses,
besides its own input, only earlier output rows and fixed parameters. The distribution
in \eqref{eq:oldweight} uses only rows below $\rho$, and \eqref{eq:majority} averages
out all final rows. In particular a previously assigned row later than the present one
cannot enter as an extra parameter. Within the block the scalar equations use only
earlier outputs. Thus at a regular reference pair, equal earlier inputs force equal
earlier outputs by induction. A first strict difference gives the same strict
comparison on output. The fixed expansion choices give the actual reference output.

For the closed graph, impose the scalar equations for every affected row and equality
of binary streams for copies. For each fixed trial the parameters of the density are
selected on clopen cells by finite comparisons of rational numbers. Conditional on
such a cell, violation of the scalar equation is effectively open, since the integral
of a rational step function is a computable continuous piecewise linear function. To
determine the obligation at a given row, simulate through the root whose final copying
step covers it. This finite computation terminates on $P$. No later trial can use the
row in a fresh block, since commitments are retained. Enumerate all violations as
these computations finish, using $d$ for the positions and the fixed codes in the
base. This gives an effectively closed graph relative to $d$ over $P$, jointly in $R$,
the input and the output. Together with the closed condition $R\in P$ this is exactly
what the second minimization requires.

For the measure estimate use \emph{chronological order} at a fixed tape. The fresh
block of a later trial is disjoint from every earlier block and every row actually
used in its change of variables. Indeed any earlier trial used only its sampling row
and its support below its target, all committed. Integrations over final rows do not
read their actual values. This allows us to compare laws without assuming the
assignments run in increasing row order.

Here is the comparison explicitly. Write $T$ for the map after a finite prefix of
trials and $T'$ for its extension by the next change on a fresh block $J$. Write $E_J$
for fair averaging over that block alone. The one-step density $D$ satisfies
\[
            E_J(D^{-1})\le 1+2\delta_*^2
\]
since $1/(1+u)=1-u+u^2/(1+u)$ and $|u|\le\delta_*\le1/2$, $E_J u=0$. By
Cauchy--Schwarz, for bounded Borel $g$,
\[
                    (E_J g)^2\le(1+2\delta_*^2)E_J(Dg^2).
\]
The law after $T$ still has a fresh fair block conditionally on the outside, by the
disjointness just proved. Therefore
\[
       \int ((E_J g)\circ T)^2\,d\mu
                 \le (1+2\delta_*^2)\int (g\circ T')^2\,d\mu.
\]
Starting with $(\int g\,d\mu)^2\le\int g^2\,d\mu$, apply the induction hypothesis to
$E_Jg$ in each step. This gives
\[
        \left(\int g\,d\mu\right)^2
             \le \exp\!\left(2\sum_{\text{trials}}\delta_*^2\right)
                                \int (g\circ T)^2\,d\mu .
\]
In any prefix the total expense is bounded by one. For each present group the cost is
at most $K\delta_*^2=2^{-2s}$, summable with total below one over all pairs $(i,r)$.
Each clopen event stabilizes after finitely many steps, by the copying schedule.
Passing to the full output law $\pi$ gives
\[
                              \mu(U)^2\le\exp(2)\pi(U)
\]
for every clopen $U$. Lemma~\ref{lem:transport} proves the required pullback of
randomness. We may now use the fixed input and positive measure conclusion of
Section~\ref{sec:timed}.

\subsection{Counting comparisons on the output space}

Fix a tape in $P$ and one completed group. Sample a fair \emph{output} array $T$, with
the already fixed initial rows treated as parameters. At each trial compute the
experiment from the actual earlier output coordinates. To test for a comparison using
only $T$, recover the input to this block by the integrals for the given sign, then
compute both hypothetical output blocks. This is local to this trial. Its truth on a
realized regular input agrees with the original comparison. Other groups need no
inversion.

Write $b^*=H_{l-1}(T)$ and let $b$ be the sampled old word. Count the trial in either
of the following cases.
\begin{itemize}
\item $Q(b^*)<e$.
\item $Q(b^*)\ge e$, the sampled $b$ equals $b^*$, and the following additional test
passes. In the copy case $G$ on the given block does not give a small ordinary word.
In the case of \eqref{eq:tilt} a comparison is available.
\end{itemize}

Fix \emph{all} rows outside $\{\rho\}\cup J$, in particular all final rows. The true
old word $b^*$ and $Q$ are then fixed. Unless the first case applies, the probability
of sampling $b^*$ using $\rho$ is at least $e$. With $\rho$ now fixed, in the copy
case the additional test has probability greater than $1/2$. In the changing case the
difference in probabilities of $E$ under the two signs is
\[
                      2\delta_*p(1-p)\ge 3\delta_*/8.
\]
Thus under fair \emph{input} the probability of a comparison is at least this
difference. Transport by the actual sign preserves the comparison almost surely by the
inverse calculation. Its output density is at most $1+\delta_*$. Consequently under
fair \emph{output} the comparison probability is at least
$(3\delta_*/8)/(1+\delta_*)\ge\delta_*/4$. The conditional probability of a counted
trial is therefore always at least
\[
                             p_0=e\delta_*/4 .
\]

Every earlier count of the same group is unchanged by resampling this $\rho$ and $J$.
Its dependence below $\lambda$ was confined to its sampling row and its committed
support. Its final rows are outside the new draw. One can thus integrate the count
factors in reverse order within this one group. There is no conditioning on counts
from intervening groups. If $N$ is the total number counted, set
\[
                        L=2^{2i+r+16},\qquad Kp_0=4L.
\]
Each factor $2^{-\ind_{\mathrm{counted}}}$ averages to at most $1-p_0/2$ in its own
draw. Hence
\begin{equation}\label{eq:count}
      \E\,2^{-N}\le (1-p_0/2)^K\le\exp(-2L),\qquad
      \pr[N<L]\le 2^L\exp(-2L)\le\exp(-L)\le 2^{-i-r}.
\end{equation}

We need this estimate at an output random over $d\oplus R$. For each identifier $i$ we
can compute from $d\oplus R$ a finite description of its group, or a blank. Running
the first $i$ complete roots suffices since every root takes at least one identifier.
The description records the exponent, cuts, finite word tables with the initial bits
already inserted, row sets, and signs. This determines the bad output event $N<L$ as a
Borel set, including the fixed expansion convention for inversion. There are only
countably many possible finite descriptions for the fixed row order. The estimate
\eqref{eq:count} used only their finite requirements, namely freshness, support,
nesting and the prescribed sizes.

Before choosing $x$, for every such description satisfying these requirements choose
by regularity an open cover of its bad event of measure at most $2^{1-i}$. For blanks
take the empty set. Include the table of all these open codes in the base. Thus at
$R\in P$ we obtain, uniformly in $i$ and effectively in $d\oplus R$, the appropriate
open test. No computation of the measure of an inverse-image boundary is needed. The
bounds have an effective geometric tail. Consequently, at the selected random output,
\begin{equation}\label{eq:many}
                     N\ge L\qquad\text{in all sufficiently late groups}.
\end{equation}
When using a full random completion of the suffix, the count ignores the completing
bits. The test therefore has exactly the same bound. This is why a fixed Borel choice
of expansions suffices for the measure calculation.

\subsection{What a failed transfer reveals}

At the actual output of a group failing \eqref{eq:limitest} write
\[
           q_l=W_\lambda(n_l),\qquad q_0=1,\qquad q_K>e .
\]
These probabilities are nonincreasing since the cut is fixed and the words are nested.
There are at most $r$ trials with $q_l\le q_{l-1}/2$. Call them losses. At all trials
$Q(b^*)=q_{l-1}>e$, so the first counting case is excluded.

Suppose $b=b^*$ and this is not a loss. The actual next word $a=y_R\pref n_l$
satisfies \eqref{eq:majority}, hence $G$ on the actual block equals $a$. Moreover $a$
is small. On every fresh block giving this value of $G$, the probability for $a$ over
the final rows exceeds $q_{l-1}/2$. Integrating over the fresh block is the same as
going back to the cut $\gamma_l$, since every other row between that cut and $\lambda$
is unused. Thus
\begin{equation}\label{eq:wordsmall}
             \pr_{\rm fresh}[G=a]\le
                 \frac{2 W_{\gamma_l}(n_l)}{q_{l-1}}\le 1/4.
\end{equation}
In particular a counted trial outside the losses must be a change trial with a
comparison and $b=b^*$. In that case the true next word determines which sign
occurred, by whether the word belongs to $S_0$.

\subsection{A rule that acts before the sign}

Fix the common input, the positions and one program number. For each pair $(i,r)$ use
the following rule on all fair tapes. At a slot $h$ consider the tape truncated before
$k_h$ and filled with zeros thereafter. All reports through this slot, the previous
signs and the current input block can be computed as mathematical functions of this
prefix and of the fixed data. On $P$ they agree with their actual values. Indeed each
previous task is stable under this truncation and every earlier sign uses a strictly
earlier position. Previous assignments can therefore be reproduced. Only the current
sign is withheld in evaluating the two possibilities at this step. Arbitrary
conventions away from valid tasks are harmless. One may skip prefixes with no
extension in $P$. The rule only needs to be a function on finite histories.

Make a prediction for the designated pair only at a change trial with these labels
when a comparison is available and the guessed word extends the sampled word. Predict
the sign for which the hypothetical output has $\ind_E$ equal to the indicator of
membership of the guessed word in $S_0$. All parts of this rule use the tape strictly
before $k_h$. In particular the actual final rows play no role in making a prediction.

On a witnessing tape take a program with eventually correct guesses. Every
sufficiently late group has all its trials late, since finitely many initial slots
touch only finitely many group identifiers. In such a failing group, when the rule
predicts, the sampled word equals the true old word. Outside the losses it then
predicts correctly by \eqref{eq:majority}. Moreover every counted trial outside the
losses gives a prediction by \eqref{eq:wordsmall}. Thus by \eqref{eq:many}, at the end
of such a group the rule for its labels has made at least
\[
                            L-r\ge 2^s
\]
predictions, with at most $r$ errors. Indeed $r\le 2^s$ and $s+1\le 2i+r+16$. The
group identifier is unique, so no unrelated predictions have entered this count on the
tape.

For a fixed pair stop the rule after $2^s$ predictions. Start with capital one,
multiply by $4/3$ on a correct answer, by $2/3$ on an incorrect one and by one on a
skip. Its expectation at every finite horizon is one by conditional fairness of the
next bit. Reaching $2^s$ predictions with at most $r$ errors in those predictions
therefore has probability at most
\begin{equation}\label{eq:pred}
                  2^r(3/4)^{2^s}\le 2^{-i-r}.
\end{equation}
Indeed the stopped capital is then at least $(4/3)^{2^s}2^{-r}$. Apply Markov at
finite horizons and increase the horizon. The displayed upper bound follows from
$2^s\ge 3(i+2r)$ and $(3/4)^3<1/2$.

The bounds \eqref{eq:pred} sum over all $i,r$. Almost surely only finitely many pairs
succeed, simultaneously for each of the countably many program numbers. On the
positive measure set supplied by Section~\ref{sec:timed} some program would instead
succeed for infinitely many pairs. This contradiction proves
Proposition~\ref{prop:limits}.\hfill$\square$

\section{Conclusion and the order without a lower bound}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:main} and Corollary~\ref{cor:rank}]
Theorem~\ref{th:rep} was proved in Sections~\ref{sec:square}--\ref{sec:finish}. It
gives Corollary~\ref{cor:limit} and the randomness assertion of
Corollary~\ref{cor:missing}. Sections~\ref{sec:clocks}--\ref{sec:many} then prove
\eqref{eq:succ}. Fix a countable jump upper bound $J_\beta$ for $F$. If no iterate up
through $\beta$ agrees with $F$ in degree on a cone, transfinite induction gives
$J_\gamma\leM F$ for every $\gamma\le\beta$. Start at the identity, use strictness of
the lower comparison and \eqref{eq:succ} at successors, and apply
Corollary~\ref{cor:limit} at nonzero limits. This gives equality at $\beta$, a
contradiction. Strict increase of the jump hierarchy gives uniqueness.

Each iterate admits a globally invariant Borel representative above the identity on a
cone, as in Section~\ref{sec:program}. Therefore the ordinal just obtained is a
surjective rank. For maps of ranks $\xi,\zeta$ the cone comparison holds exactly when
$\xi\le\zeta$, by transitivity and strictness. In particular equal rank is exactly
$\eqM$. Jump preserves degree equivalence and sends the representative of rank $\xi$
to one of rank $\xi+1$ up to $\eqM$. This proves the order and immediate-successor
assertions.
\end{proof}

\begin{corollary}\label{cor:all}
The order of \emph{all} Turing-invariant Borel maps on binary reals modulo $\eqM$ is
the ordered sum
\[
                                   \mathcal D_{\T}+\omega_1,
\]
where $\mathcal D_{\T}$ is the partial order of ordinary Turing degrees of binary
reals. Pointwise jump acts by degree jump on the first summand and by ordinal
successor on the second.
\end{corollary}
\begin{proof}
By Theorem~\ref{th:first}, a map in this domain is either constant in degree on a cone
or computes its input on a cone. In the latter case use Theorem~\ref{th:main}. In the
former case assign the constant degree, which is unique by intersection of cones. All
such degrees are realized by constant maps. Comparison between two of them is ordinary
degree comparison, as seen by taking one input above all relevant bases. Every
constant degree is below the identity eventually. The reverse comparison is impossible
since a cone contains a real outside the lower cone of any given real. This gives the
order sum and also shows the alternatives are exclusive. The jump rules follow by
applying jump on a common cone.
\end{proof}

The jump on $\mathcal D_{\T}$ here is the ordinary Turing jump. The
immediate-successor assertion of Part II is on the summand starting with the identity.

\clearpage
\appendix
\section{Literal joins at limits}\label{sec:literal}

Here we compare the columns used in Section~\ref{sec:program} with the recursion that
takes \emph{only} a join along a chosen cofinal sequence at each limit. The comparison
is useful even at the level of the statement. Equivalence separately at each earlier
position would give no immediate way to compute the join.

Let $\varphi_e$ be the enumeration of ordinary partial recursive functions used in
Section~\ref{sec:program}. Use the following concrete jump on $\C$, with fixed
effective encodings of finite lists and pairs,
\[
 H(z)(\langle e,n\rangle)=1 \quad\Longleftrightarrow\quad
    \exists k\ \varphi_e(\langle\operatorname{code}(z\pref k),n\rangle)
                       \text{ converges}.
\]
This presentation is uniformly equivalent to the oracle halting problem. The right
side is enumerable in $z$ by searching over lengths and times. A successful finite run
of an oracle computation is witnessed on some prefix, so every set enumerable in $z$
reduces to $H(z)$. In particular there is a \emph{fixed} number $c$ such that
\begin{equation}\label{eq:copy}
             H(z)(\langle c,n\rangle)=z(n)
\end{equation}
for all $n,z$. One program accepts precisely the prefixes showing a one at position $n$.

Let $I$ be a well order on $\N$. For each nonzero limit position $i$ select a sequence
$q_i$ of earlier positions such that for every $j\prec i$ there is an $n$ with $j\prec
q_i(n)$. No effectiveness or monotonicity is required. At every $x$ define, by
recursion,
\[
\begin{aligned}
 X_i &= x &&\text{if $i$ is first},\\
 X_i &= H(X_j) &&\text{if $i$ immediately follows $j$},\\
 X_i(\langle n,k\rangle)&=X_{q_i(n)}(k) &&\text{if $i$ is a nonzero limit}.
\end{aligned}
\]
These equations have a unique solution. There is a presentation containing any given
countable position $\xi$, for instance one of type $\xi+\omega$, and each limit admits
the stated choice by countability.

\begin{proposition}\label{prop:literal}
For every fixed presentation and choices of the sequences, on a cone of $x$ and
simultaneously at all its positions $i$,
\[
                       X_i(x)\eqT J_{\operatorname{otp}(I_{<i})}(x).
\]
In particular the ordinal in Theorem~\ref{th:main} works for every such presentation.
The cone base may depend on the presentation and the sequences.
\end{proposition}

\begin{proof}
Let $W_i=H(X_i)$ and let $Y$ be the column array of Section~\ref{sec:program}, so
$Y_i=H(x\oplus Y_{<i})$. We compare $X_i$ with $x\oplus Y_{<i}$.

\subhead{Reading $W$ from $Y$}
There is a continuous map $R_i$ with $R_i(x,W_{<i})=X_i$. More generally the second
argument may be any array agreeing with $W$ at all earlier positions. At the first
position project $x$. At a successor project the preceding row. At a limit take the
join of the maps already constructed for $q_i(n)$. This is continuous because each
output bit is a bit of one earlier map.

Thus every bit of $W_i$ is an open test on $(x,W_{<i})$, obtained by composing $R_i$
with a halting test. Lemma~\ref{lem:program} reads $W$ from $Y$ by one
column-preserving change of addresses. In particular $X_i\leT x\oplus Y_{<i}$ for high
$x$. Here and below a countable family of fixed continuous maps on Cantor spaces can
be read on one cone. For each output bit code a finite clopen table in the base.

\subhead{Finite paths}
For a list $p=(p_1,\ldots,p_l)$ let $P_p(z)$ read the bits
\[
         P_p(z)(n)=z(\langle p_1,\langle p_2,\ldots,
                                      \langle p_l,n\rangle\ldots\rangle\rangle).
\]
The empty list gives the identity. There is a fixed path $p_i$ with $P_{p_i}(X_i)=x$,
and for each $j\prec i$ there is a fixed path from $X_i$ to $W_j$. To see this, argue
by induction. The first position gives $x$ directly. At the successor of $j$ the value
is $W_j$ itself, and \eqref{eq:copy} gives $X_j$ in column $c$, so all paths from
there extend by a single step. At a limit, read column zero to recover a value with a
path to $x$. To recover $W_j$, use an $n$ with $j\prec q_i(n)$ and continue from the
$n$-th column.

It follows that some continuous map $S_i$ satisfies $S_i(X_i)=W_{<i}$. Simply lay out
the paths and fill excluded rows with zeros. The table of paths may be noncomputable.
An individual finite path is computable without this table.

\subhead{One program in the other direction}
We need the following variation of the open-test interpreter. For any fixed open sets
$V_n\subseteq\C^2$, at every sufficiently high $x$ there exists a single $e$ with
\begin{equation}\label{eq:path}
  H(z)(\langle e,\langle\operatorname{code}(p),n\rangle\rangle)=1
       \quad\Longleftrightarrow\quad (x,z)\in V_n
       \qquad\text{whenever }P_p(z)=x.
\end{equation}
Take $x$ computing a code for the open tests. Build the reduction of this code to $x$
into the program. Its ordinary input supplies the list $p$, so any needed bit of $x$
can be read along this list in $z$. Search for a basic rectangle witnessing
membership. A successful search uses only a finite prefix of $z$ and therefore gives a
witness for $H(z)$. Conversely such a witness gives a successful search on $z$. This
works simultaneously for all $p,z,n$ satisfying the stated equality.

For $m=\langle i,k\rangle$, use the change of addresses
\[
       D_d(r)(m)=
       r_i(\langle d,\langle\operatorname{code}(p_i),\langle d,m\rangle\rangle\rangle).
\]
For each $d,m$ this address is fixed, and $D_d$ commutes with masking. Define the open
sets for \eqref{eq:path} by
\[
       (u,z)\in V_{\langle d,m\rangle}
          \quad\Longleftrightarrow\quad H(u\oplus D_d(S_i(z)))(k)=1 .
\]
These sets are specified \emph{before} choosing $x$ or $e$. With $e$ given by
\eqref{eq:path}, substitute $d=e$, $z=X_i$ and $p=p_i$. Since $W_i=H(X_i)$, we get
\[
       D_e(W)(m)= H(x\oplus (D_e(W))_{<i})(k).
\]
By induction $D_e(W)=Y$. There are only countably many fixed maps $D_d$, so their
codes, along with those of the $S_i$, may be placed in one base. From $X_i$ we recover
$x$ along $p_i$, then $W_{<i}$ by $S_i$, then $Y_{<i}$ by $D_e$. The one integer $e$
may depend on $x$. This proves the reverse reduction. Intersect the countably many
cones on which the cuts are equivalent to their representatives
$J_{\operatorname{otp}(I_{<i})}$.
\end{proof}

\subhead{Why the cone follows the choice of presentation}
Already at $\omega$ a stronger order of quantifiers fails. For every input $x$ and
every real $w$ there is a strictly increasing $q\colon\N\to\N$ such that
\[
                            \bigoplus_n H^{q(n)}(x)\not\leT w.
\]
To prove this, take a program $d$ that, on argument $k$, halts exactly if the oracle
has a zero at $\langle k,k\rangle$. For $m=\langle d,d\rangle$ we have
$H(z)(m)=1-z(m)$ at every oracle $z$. Thus the bit in this position alternates along
the finite jumps. Given any real $b$, put
\[
                               q(n)=2n+b(n).
\]
The sequence is strictly increasing and cofinal. Reading bit $m$ of each term of the
join gives either $b$ or its complement, according to the one bit $x(m)$. Either way
the join computes $b$. Taking $b=H(w)$ proves the claim by jump strictness.

In particular, putting $w=F(x)$ at an individual input rules out agreement at that
input with \emph{every} choice of the sequence. Proposition~\ref{prop:literal} fixes
the sequences before choosing a base. Above a base computing $b$, the choice made in
this example causes no conflict with that result.

\section{Probability and fixed points}\label{sec:tools}

This appendix records some tools used in both arguments. We assume
the basic theory of integration on probability spaces, including
Fubini's theorem and bounded convergence.

\subsection{Finite information and limits}

A finite measure on a compact metric space is regular on Borel sets.
Indeed open sets are increasing unions of closed sets by distance
from their complement. The sets approximable from inside by closed
sets and from outside by open sets to any prescribed error are closed
under complements and countable unions. For the latter use summable
outer errors and approximate the union from inside by a finite
subunion first. For binary products, a compact subset of an open
set is covered inside it by finitely many cylinders. This gives the
clopen approximations used throughout. It also gives a compact set
of arbitrarily large measure on which a given countable family of
Borel maps into separable metric spaces is continuous. For each
inverse image of each basic open set, retain compact subsets of it
and its complement, losing summably small amounts, and intersect
the unions of the retained pairs. All those inverse images become
relatively clopen.

Here is the bounded martingale argument in the form needed in the
paper. Suppose $M_n$ are uniformly bounded functions, known at
stage $n$ of an increasing family of information sets, and the
conditional mean of $M_{n+1}$ given stage $n$ is $M_n$. If
$|M_n|\le B$, for rational $a<b$ begin holding a unit when
$M_n\le a$ and release it at the next $M_n\ge b$, repeating this
rule. The sum of increments $M_{n+1}-M_n$ during holding periods
up to a fixed time has mean zero, since the holding indicator is
known before the increment. Each completed passage earns at least
$b-a$ and an incomplete one loses at most $2B$. The expected number
of completed passages is at most $2B/(b-a)$. Hence infinitely many
passages have probability zero. Taking all rational pairs proves
almost sure convergence. Bounded convergence gives convergence in
$L^1$ and preserves every earlier conditional mean.

In particular if averaging a bounded function on successive cylinder
partitions, the limit has the same integral as the original function
on every cylinder. They agree almost everywhere by uniqueness of
measures on a generating algebra, adding a constant for positivity
if needed. Applied to indicators this is the density theorem for
cylinders. Conversely any bounded table of cylinder values satisfying
the parent-mean identities gives, by the same argument, a function
having precisely those cylinder averages. The conclusion also holds
for a finite product when the partitions successively inspect all
its bits.

\subsection{The cube fixed-point theorem}\label{sub:fixed}

For completeness we prove the finite-dimensional fact used in
\eqref{eq:steadyfix} and Section~\ref{sec:fields}. First consider
a triangulated $n$-simplex with vertices numbered $0,\ldots,n$.
Suppose each vertex of the triangulation is labeled by an index of
a vertex of the smallest original face containing it. The number of
small simplices bearing all $n+1$ labels is odd. In dimension zero
this is immediate. Count incidences of small $n$-simplices with
facets bearing all labels $0,\ldots,n-1$. Interior facets count
twice. Boundary ones of this kind must belong to the original face
opposite $n$, and their number is odd by induction. A small simplex
contributes once if fully labeled, twice if it has just the first
$n$ labels with one repetition, and zero otherwise. This proves
the parity assertion.

For a continuous self-map $f$ of the simplex, write points in
barycentric coordinates. Unless a vertex $v$ is already fixed,
label it by some $i$ with $v_i>f(v)_i$, possible since the sums
are equal. This label is allowed since $v_i>0$. Choose fully
labeled simplices in successive barycentric subdivisions. Their
diameters tend to zero. Indeed the vertices in one subdivided
simplex are barycenters of nested faces, and for faces of sizes
$r\le s$ the two barycenters are at distance at most
$(1-r/s)$ times the old diameter. Thus the mesh shrinks by a factor
at most $n/(n+1)$ when $n>0$. Pass to a subsequence on which all
the labeled vertices converge to the same point $u$. It satisfies
$u_i\ge f(u)_i$ for every $i$, hence equality throughout.

The cube $[0,1]^n$ lies in the simplex $x_i\ge0$, $\sum_i x_i\le n$
in $\mathbb R^n$. Clipping each coordinate to $[0,1]$ retracts that
simplex onto the cube. Precompose a cube self-map with this retraction
to obtain a simplex self-map. Its fixed point lies in the cube.
The dimension-zero case is a singleton.

\section{The determinacy used in selection}\label{sec:det}

We include a proof of the game theorem used in
Lemma~\ref{lem:select}. We follow Martin's method of coverings
\cite{Martin,MartinBook}, using the proposal and challenge
construction of \cite[\S2.1]{MartinBook}. We describe only the
properties of strategy transfer needed for determinacy.

\begin{theorem}[Borel determinacy]\label{th:det}
In a game in which two players alternately choose bits and the set
of infinite plays won by the first player is Borel, one of the
players has a winning strategy.
\end{theorem}

\begin{proof}
Allow a tree $T$ of finite positions over any set of moves.
It contains the empty position and is closed under prefixes.
At a nonterminal position the player to move chooses one legal
successor. Every terminal position has a specified winner.
The infinite plays form the branch space $[T]$ with cylinders as
a base. A strategy chooses a legal move at every position of its
player, including positions inconsistent with its earlier choices.

We first prove determinacy for an open payoff on $[T]$, allowing
arbitrary terminal labels. For an open payoff
of player I, let $U$ consist of positions whose infinite
continuations all win for I. In the subtree starting at any
$p\in U$, player II can win only by reaching an II-terminal.
Mark those terminals, then successively mark an II-position if
some child is marked and an I-position if all children are marked.
Apply the rule only at nonterminal positions and take unions at
limit stages. This stabilizes since the tree is a set. From a marked
position II can reach the target by decreasing the stage of first
marking. In the complement I can stay outside the marks and win.
Thus all positions in $U$ are determined. Mark now the positions
there won by I, together with all I-terminals, and apply the same
reachability construction with players reversed on the entire tree.
From this region I wins. From outside it II can avoid the region
and switch to a winning strategy at the first visit to $U$. If
that never happens, an infinite play loses for I by openness.
This proves the clopen case as well.

\subhead{Covers and transfer}
A $k$-cover of $T$ consists of a new labeled game tree $S$, a
length- and prefix-preserving projection $\pi\colon S\to T$, and
a map taking each strategy $\sigma$ in $S$ to a strategy
$\phi(\sigma)$ of the same player in $T$. We impose these conditions.
\begin{enumerate}
\item Through length $k$ the trees agree, including terminal status
and labels, the projection is the identity, and moves from positions
of length less than $k$ are unchanged by transfer.
\item For every $n$, the transferred moves from positions of length
less than $n$ depend only on the given moves at lengths less than $n$.
\item If $\sigma$ permits no terminal loss through length $n$, then
neither does $\phi(\sigma)$. If $\sigma$ permits no terminal loss at
any length, each infinite play following $\phi(\sigma)$ lifts to an
infinite play following $\sigma$ with exactly that projection.
\end{enumerate}
A strategy permits a loss if some legal play following it has that
outcome. These properties compose, with the smaller depth of
agreement. Projections on branch spaces are continuous. A winning
strategy for the inverse image of a payoff transfers to a winning
strategy for that payoff, by the third property.

\subhead{One closed set}
For closed $C\subseteq[T]$ and any $k$, we construct a $k$-cover
in which $\pi^{-1}C$ is clopen. Leave the first $k$ moves
unchanged. After each nonterminal position $p$ of length $k$,
call the player to move $P$ and the other player $Q$. Given a
possible next move $a$, consider all nonterminal extensions $z$
of $pa$ of length at least $k+2$ whose cylinder misses $C$.
Take the prefix-minimal such extensions as a set $Z_a$. They are
pairwise incompatible. Every infinite play through $pa$ outside
$C$ has such a prefix, since $C$ is closed.

In $S$ the move by $P$ is $(a,U)$ where $U\subseteq Z_a$.
If $pa$ is terminal, retain its winner. Otherwise $Q$ has two
options.
\begin{itemize}
\item Accept the proposal and play an ordinary legal next move.
Play continues as in $T$ until reaching a $z\in Z_a$, where it
ends with $P$ winning if $z\in U$ and $Q$ winning otherwise.
\item Challenge by naming some $z\in U$. This move plays the next
symbol of $z$ and the remaining moves up to $z$ are forced, one
symbol at a time. From $z$ play continues as in $T$ without the
new stopping rule.
\end{itemize}
In both cases retain all original terminal winners. Projection
forgets the declarations. Infinite accepting plays project into
$C$, whereas infinite challenging plays project outside it.
Thus the inverse image of $C$ is decided after $k+2$ moves.

We give both strategy transfers. Up to $p$ copy the strategy.
For a strategy of $P$ in $S$, play its ordinary $a$ and remember
its $U$. Simulate acceptance until an exit $z\in Z_a$. For
$z\notin U$ this simulation already gives a terminal loss for $P$
in $S$, so continue arbitrarily. For $z\in U$ reinterpret the
history as a challenge to $z$ and continue the given strategy from
there. This is consistent since $P$ had only forced moves during
the challenge, and the projection of the past is unchanged.

For a strategy of $Q$ in $S$, on seeing $a$ let $V$ be the set
of $z$ which this strategy challenges in reply to \emph{some}
proposal $(a,U)$. For each such $z$ fix a witnessing $U$ by a
predetermined well-order. The proposal $(a,Z_a\setminus V)$ must
be accepted, since any challenge would belong to $V$. Simulate
this acceptance until an exit. At $z\notin V$ the simulated play
gives a terminal loss for $Q$ in $S$, so continue arbitrarily.
At $z\in V$ switch to the witnessing proposal and the challenge
to $z$. Again every intervening move was forced in this history.

These prescriptions depend only on the current position and on moves
of the given strategy up to that length. Even the search through
all proposals uses only replies at length $k+1$. At inconsistent
positions use fixed legal moves. A finite loss downstairs either
lifts to one at the same length or was preceded by a simulated
loss upstairs. In the absence of any terminal loss upstairs an
infinite play lifts by the described simulation, with at most one
change of history. This proves all transfer properties.

\subhead{Passing to a sequence of covers}
Suppose $T_0=T$ and $T_{j+1}$ is a $(k+j)$-cover of $T_j$ for
$j\in\N$. At each finite length, the positions and their terminal
data are eventually identical. Taking these stabilized levels gives
a tree $T_\infty$. The projections onto $T_j$ at length $n$ are
the finite compositions from any sufficiently late level. Their
values are independent of the level because later projections
are the identity there.

For a strategy on $T_\infty$ transfer its moves below length $n$
to $T_j$ as follows. Copy those moves to a sufficiently late tree,
complete arbitrarily to a strategy and use the finite composition
down to $T_j$. Restrict the result to moves below length $n$.
The first two properties give independence of completion and
starting level, and compatibility as $n$ increases. Thus we obtain
strategies $\sigma_j$ with each the transfer of the next.
Absence of terminal losses through length $n$ descends by the same
finite composition. In particular if there are no terminal losses
on $T_\infty$, all the $\sigma_j$ have none. Lift an infinite
play on $T_j$ consistent with $\sigma_j$ one level at a time.
Its prefixes of each finite length stabilize, giving a branch of
$T_\infty$ consistent with the original strategy. This proves that
the projections from $T_\infty$ to $T_j$ are $(k+j)$-covers.

\subhead{Borel construction}
By induction on Borel expressions we show that for any game tree
and prescribed depth there is a cover making the inverse image
of the payoff clopen. Closed sets were treated above. Complement
requires no change of cover. For a union $\bigcup_j A_j$, form
successive covers of depths $k+j$, making the current inverse
image of $A_j$ clopen at step $j$. This use of induction is valid
because pulling back the expression by a continuous projection
preserves the operations and takes closed leaves to closed sets.
At the stabilized tree every one of these inverse images is clopen,
so the union is open. Apply the closed-set construction to the
complement at depth $k$ and compose. This proves the induction.
The clopen game has a winning strategy and transfer gives the
desired winning strategy in the original game.
\end{proof}

\noindent\begin{minipage}{\textwidth}
\small
\textsc{School of Mathematical Sciences and School of Pre-university,}\\
\textsc{Dalian Minzu University}\\[0.4em]
\textit{Email address:}\enspace
\href{mailto:wangruijun@dlnu.edu.cn}{\texttt{wangruijun@dlnu.edu.cn}}
\end{minipage}
\end{document}